\documentclass[11pt]{article}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{url}
\usepackage[final]{showkeys}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\usepackage{bm}

\usepackage[margin=1in]{geometry}

\usepackage{titlesec}

\titlespacing*{\section}{0pt}{11pt plus 2pt minus 2pt}{8pt plus 1pt minus 1pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{6pt plus 1pt minus 1pt}

\usepackage[vlined]{algorithm2e}

\usepackage{fullpage}

\usepackage{stmaryrd}

\usepackage[colorlinks=true, allcolors=blue]{hyperref}

\usepackage{latexsym}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\AppendixBanner}{%
  \hbox to \textwidth{%
    \leaders\hbox{\rule[.55ex]{1em}{0.5pt}}\hfill
    \enspace\textbf{APPENDIX}\enspace
    \leaders\hbox{\rule[.55ex]{1em}{0.5pt}}\hfill
  }%
}

\makeatletter
\def\ps@appendix{%
  \let\@mkboth\markboth
  \def\@oddhead{\AppendixBanner}%
  \def\@evenhead{\AppendixBanner}%
  \def\@oddfoot{\hfil\thepage\hfil}%
  \def\@evenfoot{\hfil\thepage\hfil}%
}
\makeatother

\usepackage{xpatch}
\makeatletter
\xpatchcmd{\proof}{\itshape}{\normalfont\bfseries}{}{}
\xpatchcmd{\proof}{\@addpunct{.}}{\@addpunct{:}}{}{}
\makeatother
\usepackage{booktabs}
\hypersetup{pdftitle={Linear and almost linear deterministic and randomized algorithms for the directed bottleneck path problem and for deterministic graphical games},
  pdfauthor={Uri Zwick},
  pdfsubject={Comparison algorithms for bottleneck paths, rooted bottleneck spanning trees and deterministic graphical games},
  bookmarksnumbered=true}
\DontPrintSemicolon
\SetKwProg{Routine}{Procedure}{}{}
\SetKw{Ret}{return}
\SetAlFnt{\small}
\newcommand{\IteratedScan}{\mathsf{IteratedScan}}
\newcommand{\NestedScan}{\mathsf{NestedScan}}
\newcommand{\Bmax}{B_{\max}}
\newcommand{\rounddown}[2]{\lfloor #1\rfloor_{#2}}
\newcommand{\Narrow}{\mathsf{Narrow}}
\SetKw{BreakLoop}{break}
\newcommand{\Insert}{\mathsf{Insert}}
\newcommand{\Undo}{\mathsf{Undo}}
\newcommand{\Split}{\mathsf{Split}}
\newcommand{\Geometric}{\mathsf{Geometric}}
\newcommand{\Wtot}{W_{\mathrm{total}}}
\newcommand{\Wto}{W_{\mathrm{unfinished}}}
\newcommand{\Wfin}{W_{\mathrm{finished}}}
\newcommand{\Partition}{\mathsf{Partition}}
\newcommand{\Scan}{\mathsf{Scan}}
\newcommand{\Explore}{\mathsf{Explore}}
\newcommand{\positive}{\mathsf{positive}}
\newcommand{\negative}{\mathsf{negative}}
\newcommand{\timeout}{\mathsf{timeout}}
\newcommand{\Search}{\mathsf{Search}}
\newcommand{\yes}{\mathsf{yes}}
\newcommand{\no}{\mathsf{no}}
\newcommand{\E}{\mathbb E}
\newcommand{\Inspect}{\mathsf{Inspect}}
\newcommand{\heading}[1]{\par\smallskip\textbf{#1.}\enspace\ignorespaces}
\newcommand{\questionheading}[1]{\par\smallskip\textbf{#1}\enspace\ignorespaces}

\title{Linear and almost linear deterministic and randomized\\[2pt]
algorithms for the directed bottleneck path problem\\[2pt]
and for deterministic graphical games}
\author{Uri Zwick}
\date{17 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\begin{center}
{\LARGE\bfseries \@title\par}
\vspace{7pt}
{\large \@author\par}
{\small Blavatnik School of Computer Science and AI, Tel Aviv University, Israel\par}
\vspace{3pt}
{\small Preliminary version \enspace$\cdot$\enspace \@date\par}
\end{center}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Given a directed graph with~$n$ vertices and~$m$ real-weighted edges, we
seek a path from~$s$ to~$t$ minimizing its largest edge weight. After
linear preprocessing we solve this problem in~$O(m)$ expected time by a
Las Vegas algorithm and in $O(m\alpha(n))$ worst-case time deterministically,
where~$\alpha$ is the inverse Ackermann function.
Both algorithms access weights only through comparisons. The randomized
algorithm limits the cost of repeated reachability searches by giving each
trial a random work budget. The deterministic algorithm nests scans with
increasing budgets. Its time bound is tight in a model allowing key
comparisons and binary prefix tests, even with credit for repeated work
at the same endpoint. We prove the same upper bounds for rooted bottleneck
spanning trees and announce corresponding bounds for deterministic
graphical games with a specified start vertex. We also announce
deterministic algorithms for all destinations in the path problem
and for all starting vertices in the game problem.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E,w)$ be a directed graph with $n=|V|$ vertices and $m=|E|$
edges, where $w:E\to\mathbb{R}$ is the weight function.
Given $s,t\in V$, the \emph{bottleneck path problem} asks
for the value
\[
 b(s,t)=\min_{Q:s\leadsto t}\ \max_{e\in Q} w(e)
\]
and a path attaining it. Equivalently, at what weight does~$t$ first become
reachable from~$s$ if we admit the edges in order of increasing weight?
Reversing the order of comparison gives the maximum-capacity or widest
path problem.

In the \emph{bottleneck spanning tree problem} we are given a root~$s$ and
minimize $\max_{e\in T} w(e)$ over spanning out-trees~$T$ rooted at~$s$.
The least threshold at which~$s$ reaches every vertex is precisely this value.
A search at that threshold supplies the tree. Its individual root-to-vertex
paths need not be optimal. Computing the optimum for \emph{every} destination
is a different problem.

\heading{Conventions and preprocessing}
We assume distinct edge weights, no loops or parallel edges, and that
every vertex is reachable from~$s$. Thus $n-1\le m\le n(n-1)$.
For~$s=t$ or a one-vertex tree return the empty witness and~$-\infty$ immediately.

On an input of size $n_0+m_0$ these conventions take linear time to enforce.
Discard loops and keep a lightest edge per ordered pair, processing one
tail at a time in an array indexed by head and timestamped by tail.
Keep the surviving edges in input order. Report infeasibility if~$t$ is
unreachable, or if any vertex is unreachable in the tree problem.
Discard unreachable vertices and renumber the rest. Break ties by input
index and return original weights and edges.

Hereafter~$n,m$ refer to the resulting graph. We use weight comparisons
and unit-time operations on indices, pointers and counters of
$O(\log(m_0+n_0+2))$ bits. All logarithms are binary.

\begin{theorem}[Randomized search]\label{thm:rand}
For either problem a Las Vegas algorithm returns the optimum and a
witness in~$O(m)$ expected time and~$O(m)$ worst-case space.
\end{theorem}

Only trial budgets are random. For each input we take expectations over independent fair bits.

Both problems need~$\Omega(m)$ comparisons. On~$q$ paths $s\to u_i\to t$
with distinct~$u_i$ and all first edges lighter than all second edges,
either optimum is the minimum of the~$q$ second weights.

\subsection{Background}

The threshold method of Edmonds and Fulkerson~\cite{EF} reduces bottleneck
paths to reachability tests. If the median is feasible we discard heavier
edges. Otherwise, in an undirected graph we contract each component formed
by edges of weight at most the median. This gives linear time~\cite{Camerini,GT}.
Contracting a directed edge can introduce a path in the wrong direction.

Gabow and Tarjan~\cite[Section 2]{GT} gave a deterministic
$O(\min\{m+n\log n,m\log^* n\})$ time bound for both directed problems
when~$m\ge n$.
Their algorithm scans successive intervals of ranks, refining only
the first interval that makes the prefix feasible. Chechik, Kaplan, Thorup, Zamir and
Zwick~\cite[Section 2]{CKTZZ} observed that the algorithm already
uses~$O(m)$ weight comparisons.

Using sampled thresholds, Chechik et al.~\cite[Sections 3 and 5]{CKTZZ}
obtained $O(m\beta(m,n))$ expected time in the comparison model, with
$\beta(m,n)=\min\{i\ge1:\log^{(i)}n\le m/n\}$ for $m\ge n$.
Here~$\log^{(i)}$ denotes~$i$ iterations of the logarithm.
Their linear-time word-RAM algorithm uses the representation of weights.

\heading{All destinations}
We also obtain a deterministic $O(m\sqrt{\log n})$-time algorithm
that computes all the values~$b(s,v)$ and a single tree attaining them
simultaneously. This matches the expected running time of the randomized
algorithm of Duan, Lyu, Wu and Xie~\cite{DLWX}, which improves
on the earlier bound of Duan, Lyu and Xie~\cite{DLX}.
Adapting the grouping idea of~\cite[Section~4.3]{DLWX}, we group edge
weights along a spanning-tree walk and use weighted medians to choose
the thresholds deterministically.

\heading{Deterministic graphical games}
Gorbachev~\cite{G} reduces the directed single-pair problem to these games
in linear time and gives a counterexample to the procedure in the proof
of Lemma~8 of~\cite{CKTZZ}. Our algorithms extend to the games directly.
Consider a turn-based two-player zero-sum game of perfect information
with terminal payoffs and infinite play worth zero. Let~$n$,~$m$ and~$k$
count the vertices, moves and terminals, respectively. From a specified
start we can find the value and optimal positional strategies for both
players in $O(n+m)$ expected time or $O(n+m\alpha(n))$ deterministic time.
The prefix test maintains the vertices from which one player can force
a visit to a growing set of terminals.

Using the grouping idea above, we can also compute all values and one
pair of positional strategies optimal from every starting vertex in
$O(n+m\sqrt{\log(k+2)})$ deterministic time.
A more complete and polished version of this paper is planned and will
include the proofs of the results for all destinations and for graphical games.

\heading{From trees to paths}
Following Chechik et al.~\cite[Section 4]{CKTZZ}, delete edges into~$s$.
Sample a uniform remaining edge
with head~$v$, find $\lambda=b(s,v)$, and find all vertices~$S$ reached
at threshold~$\lambda$. If~$S=V$, return~$\lambda$. Otherwise contract~$S$ to~$s$, drop edges entering~$S$, keep lightest parallel edges and
repeat. Every exit from~$S$ is heavier than~$\lambda$. Taking the last
exit of an optimal path, or prefixing an exit by a path inside~$S$,
shows that each remaining bottleneck value is unchanged.
Order the~$q$ current edges for analysis by the bottleneck values of
their heads. A sample at position~$i$ removes at least~$i$ edges.
Thus the expected next size is at most $(q-1)/2$, and the expected
total size is at most~$2m$. Rebuilding and recovering a tree take~$O(m)$ expected time. We handle both problems directly to preserve
worst-case guarantees.

\subsection{The cost of a successful search}\label{sec:example-chain}

Consider a chain $v_0\to v_1\to\cdots\to v_q=t$ of~$q$ edges with distinct
negative weights. Add $s\to v_0$ of weight 1 and~$q-1$ edges from~$s$ to
distinct dead ends of weights $2,\ldots,q$, where~$q\ge2$ is a power of two.
The first median test, admitting just the chain, fails. We can keep every
chain edge in the working graph, although none of its vertices is reachable.

If we now test the lower half of the remaining weights, we reach~$t$.
Each of the~$\log q$ successful tests at thresholds $q/2,q/4,\ldots,1$
can scan the entire chain, even if it stops on reaching~$t$. The partitions
cost~$O(q)$ in total, but the scans cost $\Theta(q\log q)$. We limit the
repeated work by giving each trial a random budget and searching recursively
if the budget runs out.

\begin{figure}[!t]
\centering
\begin{minipage}{\linewidth}
\hrule height .55pt
\vspace{4pt}
\begin{algorithm}[H]
\Routine{$\Search((\ell,r])$}{
  \eIf{$r-\ell=1$}{
    \eIf{$\Insert((\ell,r],\infty)=\positive$}{
      \Ret $w(e_r)$\;
    }{
      \Ret $+\infty$\;
    }
  }{
    $k\gets\Split((\ell,r])$\;
    $J\gets\Geometric(1/2)$\;
    \If{$\Explore((\ell,k],(k-\ell)\,4^J)\ne\negative$}{
      $x\gets\Search((\ell,k])$\;
      \lIf{$x<+\infty$}{\Ret $x$}
    }
    \Ret $\Search((k,r])$\;
  }
}
\BlankLine
\Routine{$\Explore((\ell,r],B)$}{
  $\mathit{reply}\gets\Insert((\ell,r],B)$\;
  \lIf{$\mathit{reply}\ne\negative$}{$\Undo()$}
  \Ret $\mathit{reply}$\;
}
\end{algorithm}
\vspace{2pt}
\hrule height .4pt
\end{minipage}
\caption{Randomized search. A trial keeps its changes exactly when it returns $\negative$.}\label{fig:search}
\end{figure}

\section{The randomized algorithm}\label{sec:rand}

Number the edges $e_1,\ldots,e_m$ by increasing weight, for analysis only.
An interval~$(\ell,r]$ consists of $e_{\ell+1},\ldots,e_r$ and has length~$r-\ell$. Thus~$(r,r]$ is empty. Put $E_i=(0,i]$ and
$G_i=(V,E_i)$. A prefix~$E_i$ is \emph{positive} if~$s$ reaches~$t$ in~$G_i$, or reaches every vertex for the tree problem. Otherwise it is
\emph{negative}. We seek~$w(e_{r^*})$, where~$r^*$ is the first positive rank.

A \emph{trial} is a call to $\Explore(Y,B)$ on a nonempty interval $Y=(\ell,r]$
following the current negative prefix~$E_\ell$. The trial has the sign
of~$E_r$. It is positive exactly when~$r\ge r^*$. Either kind of trial can
time out.

\subsection{Searching one interval}\label{sec:basic}

Start with an empty graph on~$V$, mark only~$s$ and call $\Search((0,m])$
in Figure~\ref{fig:search}. On entry to $\Search((\ell,r])$ the shared graph
contains exactly the negative prefix~$E_\ell$. If $X=(\ell,r]$ contains~$e_{r^*}$ the call returns its weight. Otherwise it commits all of~$X$
and returns~$+\infty$.

We pass endpoints by value. In one shared array, positions $\ell+1,\ldots,r$
of each input interval hold exactly its edges in arbitrary order. Thus a
singleton at position~$r$ is~$e_r$. For $r-\ell\ge2$, $\Split((\ell,r])$
rearranges just these positions by deterministic linear selection~\cite{BFPRT}
and returns $k=\lfloor(\ell+r)/2\rfloor$. The $\lfloor |X|/2\rfloor$
lightest edges occupy $L=(\ell,k]$ and the rest occupy $R=(k,r]$.
Neither half need be sorted. The cost is $O(|X|)$.

$\Insert((\ell,r],B)$ inserts the interval and updates reachability, leaving its changes
in place. Count one unit per insertion and one per inspection of a
reachable edge. It returns $\positive$ as soon as~$t$ is marked
(all vertices for a tree), $\negative$ if the update finishes without
success, and $\timeout$ if another unit is needed after~$B$ units.
If the last allowed unit completes the update, its reply takes priority over timeout.
The direct call to~$\Insert$ in the singleton case has no limit.

The call $\Undo()$ restores the lists and marks to their state before the trial.
Even after success we undo the changes, since a smaller prefix may suffice.
Only~$\Search$ tosses coins. Each~$J$ counts heads before the first tail
in a fresh sequence of fair tosses. Thus $\Pr[J=i]=2^{-(i+1)}$ for~$i\ge0$.
The budget starts at $k-\ell=|L|$ and quadruples for each head.

\subsection{Why a timeout is safe}\label{sec:safe}

We prove the specification of $\Search((\ell,r])$ by induction on~$|X|$.
It holds for a singleton by the definition of~$\Insert$. For a larger
interval, if the trial on~$L$ returns $\negative$,
then all of~$L$ has been inserted and the enlarged prefix is negative.
We can proceed directly to~$R$. On either other reply,~$\Explore$
has restored the original state. We search~$L$ recursively. By
induction we either get the answer or have permanently inserted all
of~$L$ without reaching the target. Thus whenever we reach the last
line, the committed prefix is~$E_k$, as required by $\Search((k,r])$.

A timeout makes no assertion about reachability. For example, take the
path $s\to a\to t$ with weights 1 and 2. A trial on the first edge with~$B=1$ times out just after inserting it. The recursive call on that
singleton must insert the edge permanently and return~$+\infty$.
Returning its weight would give the wrong answer.

The initial call returns~$w(e_{r^*})$ for every sequence of choices since
the full graph is positive. One search on the preprocessed graph using edges of original weight
at most this value gives a witness from the discovery edges.
The vertices reached using strictly lighter edges certify optimality.
They include~$s$, omit a required vertex and have no strictly lighter
outgoing edge.

\par\smallskip\textbf{Which trials are positive?}\enspace
Distinguish the interval~$X$ of a search from the interval~$L$ of its trial.
The interval~$X$ can contain the answer even when its trial is
negative. In that case~$e_{r^*}$ lies in~$R$.

Take the sixteen edges~$s\to v_i$ of weights $i=1,\ldots,16$ and~$t=v_6$. In this run we take each interval in increasing rank order for both the
insertions and the subsequent inspections. A dash denotes an unrestricted singleton insertion.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}cccrrll@{}}
\toprule
Call $X$ & Inserted & $J$ & $B$ & Work & Reply & Next action\\
\midrule
$(0,16]$ & $(0,8]$ & 1 & 32 & 14 & positive & search $(0,8]$\\
$(0,8]$ & $(0,4]$ & 0 & 4 & 4 & timeout & search $(0,4]$\\
$(0,4]$ & $(0,2]$ & 1 & 8 & 4 & negative & search $(2,4]$\\
$(2,4]$ & $(2,3]$ & 1 & 4 & 2 & negative & search $(3,4]$\\
$(3,4]$ & $(3,4]$ & -- & -- & 2 & negative & return $+\infty$\\
$(4,8]$ & $(4,6]$ & 1 & 8 & 4 & positive & search $(4,6]$\\
$(4,6]$ & $(4,5]$ & 1 & 4 & 2 & negative & search $(5,6]$\\
$(5,6]$ & $(5,6]$ & -- & -- & 2 & positive & return 6\\
\bottomrule
\end{tabular}
\end{center}

The first trial inserts eight edges and reaches~$t$ on the sixth
inspection. It finishes in 14 units and undoes its changes. The second
trial spends its four units on insertions and times out. The next three
rows settle~$(0,4]$, leaving all four edges in the graph.

The calls on $(0,16],(0,8],(4,8],(4,6]$ and~$(5,6]$ all contain rank 6.
The first four try $(0,8],(0,4],(4,6]$ and~$(4,5]$, respectively.
Only~$(0,8]$ and~$(4,6]$ contain rank 6, so only these trials are
positive. The last row calls~$\Insert$ directly, so it is outside the trial count.

The 34 work units in the table include 4 spent on a timeout,
$14+4=18$ on finished positive trials, $4+2+2=8$ on finished negative
trials and 4 on singleton insertions. Thus 26 units went to trials
that finished. Only 12 units of work became permanent.

\begin{figure}[!t]
\centering
\begin{minipage}{\linewidth}
\hrule height .55pt
\vspace{4pt}
\begin{algorithm}[H]
\Routine{$\Insert((\ell,r],B)$}{
  $q\gets0$\quad\tcp*{work so far}
  Start an empty queue and an empty undo log\;
  \ForEach{edge $(u,v)$ in $(\ell,r]$, in array order}{
    \lIf{$q=B$}{\Ret $\timeout$}
    Prepend $(u,v)$ to the outgoing list of $u$ and log the old head\;
    $q\gets q+1$\;
  }
  \ForEach{edge $(u,v)$ in $(\ell,r]$, in array order}{
    \lIf{$u$ has an old mark}{$\Inspect(u,v)$}
  }
  \While{the queue is nonempty}{
    Remove its first vertex $u$\;
    \lForEach{edge $(u,v)$ on the outgoing list of $u$}{$\Inspect(u,v)$}
  }
  \Ret $\negative$\;
}
\BlankLine
\Routine{$\Inspect(u,v)$ \quad \textnormal{(local to the current insertion)}}{
  \lIf{$q=B$}{\Ret $\timeout$ from $\Insert$}
  $q\gets q+1$\;
  \If{$v$ is unmarked}{
    Mark $v$, log the mark and enqueue $v$\;
    \lIf{$t$ is marked (path) or all vertices are marked (tree)}{\Ret $\positive$ from $\Insert$}
  }
}
\end{algorithm}
\vspace{2pt}
\hrule height .4pt
\end{minipage}
\caption{Incremental reachability. A timeout or success in $\Inspect$ ends the insertion.}\label{fig:insert}
\end{figure}

\subsection{Incremental reachability and undo}\label{sec:state}

Write~$V_i$ and~$A_i$ for the vertices and edges reachable from~$s$ in~$G_i$. An edge of~$E_i$ is reachable if its tail is reachable, or
equivalently if a directed walk from~$s$ in~$G_i$ can end with that edge.

Figure~\ref{fig:insert} implements~$\Insert$. At entry the graph has edge set~$E_\ell$
and its marked vertices are~$V_\ell$. We call these marks \emph{old}. A vertex marked during the
update is \emph{new}. All edges are inserted before any inspections.
This lets us scan the outgoing list of a new vertex just once.

For the tree problem keep a count of marked vertices. The test for
timeout is made just before spending a unit. Thus a final inspection
can give either kind of finished reply even when it brings~$q$ to~$B$.

\heading{Correctness and cost}
Every mark has a witnessing path. On a negative reply all edges out
of marked vertices have been accounted for. Old edges out of old
marks were handled earlier, new edges out of old marks were inspected
in the second loop, and new marks had their full lists scanned.
Thus for $Y=(\ell,r]$ the marks give exactly~$V_r$ and
\[
                  q=|Y|+|A_r\setminus A_\ell|.
\]
The second loop takes $O(|Y|)$ time and follows~$|Y|$ insertions.
Each new mark has its own discovery edge, so inspections pay for queue
operations. To undo, restore list heads in reverse order, clear every
logged mark, reset the mark count and discard the queue. To keep an
update, make the new marks old and discard the log. After a negative reply,
the committed prefix is~$E_r$. Reuse the queue
and log between calls. The time, including undo, is $O(1+q)$.

\heading{Permanent work}
Each edge is inserted permanently at most once and inspected in a
permanent update at most once, possibly much later. Thus permanent
updates use at most~$2m$ units, including the last singleton.
A single trial also needs at most~$2m$ units.

\subsection{The expected running time}\label{sec:basic-cost}

\heading{Drawing the budget}
For $a=|L|=k-\ell$ we can stop drawing bits once the count~$i$ of heads satisfies
$a4^i\ge2m$. Further heads cannot affect the update. The stored
budget is less than~$8m$, and we use at most two fair bits in
expectation.

A trial \emph{finishes} on either $\positive$ or $\negative$.
Fix the history just before its draw. This fixes the interval, the graph,
the inspection order and the number~$c$ of units needed to finish,
including early stopping on success. For $B=a4^J$ its work is
$W=f+u$, where
\[
 (f,u)=
 \begin{cases}
 (c,0)&\text{if }B\ge c,\\
 (0,B)&\text{if }B<c.
 \end{cases}
\]
Here~$f$ is work on a finished trial and~$u$ is work on an unfinished
one. Each is zero on the other outcome. Earlier choices determine which
trials occur. Even given those choices,
the current draw determines which sum receives the work.

For example, with~$a=8$ and~$c=70$, the trial needs at least two heads.
\begin{center}
\small
\begin{tabular}{@{}ccrrr@{}}
\toprule
Draw & Probability & Timeout work $u$ & Finished work $f$ & Total $W$\\
\midrule
$J=0$ & $1/2$ & 8 & 0 & 8\\
$J=1$ & $1/4$ & 32 & 0 & 32\\
$J\ge2$ & $1/4$ & 0 & 70 & 70\\
\midrule
\multicolumn{2}{@{}l}{Expectation} & 12 & 17.5 & 29.5\\
\bottomrule
\end{tabular}
\end{center}
Given that the trial finishes, it costs 70 units. Its finishing outcomes
contribute only $(1/4)\cdot70=17.5$ units to the expectation.

\begin{lemma}[Work spent on timeouts]\label{lem:timeouts}
Let $\Wto$ and $\Wfin$ be the sums of~$u$ and~$f$, respectively,
over all trials in one execution. Then $\E[\Wto]\le 2\E[\Wfin]$.
\end{lemma}
\begin{proof}
Condition on the history just before~$\Search$ draws~$J$. We now have
fixed~$a$ and~$c$ with $a\le c\le2m$. Let~$j$ be the least nonnegative
integer with $4^ja\ge c$. The trial finishes with probability
$p=\Pr[J\ge j]=2^{-j}$. Thus the finishing outcomes contribute
$\E[f]=p c$ to its conditional expected work.

For each~$i<j$, drawing~$J=i$ spends~$4^ia$ units on a timeout. Hence
\[
 \E[u]=\sum_{i=0}^{j-1}\frac{4^ia}{2^{i+1}}
 =\frac a2(2^j-1)
 \le\frac{p}2\,4^ja\le 2p c=2\E[f].
\]
Here $4^ja<4c$ by minimality of~$j$ if~$j>0$, and the sum is empty
if~$j=0$. There are at most~$m-1$ trials, one per split. Give missing
trials zero work. Taking expectations and summing over the trials in
order of occurrence proves the lemma.
\end{proof}

\begin{corollary}\label{cor:finished}
The total trial work $\Wtot=\Wfin+\Wto$ satisfies
$\E[\Wtot]\le3\E[\Wfin]$. Singleton insertions are counted separately.
\end{corollary}

\subsection{Bounding the work of positive trials}

How much do the repeated successful insertions cost? A very costly scan may
be repeated, but the intervals of all positive trials shrink geometrically.
In addition, the probability of finishing such a trial decreases with its
cost relative to the size of the interval.

\begin{lemma}[Nesting of positive trials]\label{lem:nesting}
Let $L_1,\ldots,L_k$ be the intervals of the positive trials in the order
they occur, including those that time out. They all contain~$e_{r^*}$.
If~$k>0$, then $|L_1|\le m/2$. For~$i<k$ we have
$L_{i+1}\subset L_i$ and $|L_{i+1}|\le |L_i|/2$.
\end{lemma}
\begin{proof}
The prefix before a trial is negative, so the trial is positive exactly
when its interval contains~$e_{r^*}$. Consider any such trial. Its reply is
either $\positive$ or $\timeout$. In both cases we search its interval
recursively. That search returns the answer, which passes straight
back through all pending calls. Every later trial therefore takes place
within this interval. Each trial tests only the lighter half of its current
interval, giving both size bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rand}]
By Section~\ref{sec:safe} the answer is correct. By
Corollary~\ref{cor:finished} it suffices to bound $\E[\Wfin]$.
Finished negative trials and all singleton insertions together use at
most~$2m$ units on every run, since their updates are permanent.

For a positive trial, condition as in Lemma~\ref{lem:timeouts}. Its
sign is fixed before the draw, even though the reply may be a
timeout. Since $4^ja\ge c$, we have
\[
 \E[f\mid\text{history}]=2^{-j}c\le\sqrt{ac}\le\sqrt{2ma}.
\]
If~$c$ is large compared with~$a$, the trial is correspondingly unlikely
to finish. For instance, the trial with~$a=8$ and~$c=70$ above contributes~$17.5$ units in conditional expectation if positive.

For clarity, associate with each encountered trial the work~$f$ it
contributes if positive and zero if negative. Its sign is determined
by the prefix and the interval, so the conditional expectation of this
quantity is at most~$\sqrt{2ma}$ on a positive trial and zero
otherwise. Taking expectations and summing over the trials gives
\[
 \E\Bigl[\sum_{\text{positive trials}}f\Bigr]
 \le \E\Bigl[\sum_{i=1}^k\sqrt{2m|L_i|}\Bigr].
\]
Now Lemma~\ref{lem:nesting} gives the following bound on every run.
\[
 \sum_{i=1}^k\sqrt{2m|L_i|}
 \le\sqrt{2}\,m\sum_{i\ge1}2^{-i/2}=O(m).
\]
Thus $\E[\Wtot]=O(m)$. Each trial pays for its split and undo since
$W\ge a$ and $|X|\le3a$. There are at most~$m-1$ splits, as each
divides one interval into two, and at most two recursive calls per split.
Each draw takes at most two bits in expectation. Initialization and
witness recovery take linear time. The graph, edge array, selection
space, queue, log and $O(1+\log m)$ frames use~$O(m)$ space.
\end{proof}

\section{Prefix costs}\label{sec:cost}

In Section~\ref{sec:example-chain}, admitting a single edge makes
a long chain of old edges reachable. How can we tell whether adding
an interval of edges will cause a large amount of work, even if~$t$
remains unreachable? The same $\Explore$ procedure answers this
question.

\heading{Counting edges}
For $0\le i<r^*$ define the \emph{prefix cost} of~$E_i$ by
\begin{equation}\label{eq:cost}
                         P_i=i+|A_i|.
\end{equation}
Recall that~$A_i$ consists of the edges reachable from~$s$ in~$G_i$.
Each edge contributes one unit on insertion and another unit when
it becomes reachable. The chain in Section~\ref{sec:example-chain}
costs~$q$ units to insert while unreachable, and a further~$q$ units
to inspect once we reach it.

For~$i\ge r^*$ set $P_i=+\infty$. This convention lets us treat
reaching the answer as exceeding every finite budget, however early
the trial actually stops. We have~$P_0=0$, and all finite prefix
costs are at most~$2i<2m$ at their respective ranks~$i$.

\heading{Incremental cost}
Call the prefix~$E_\ell$ already inserted permanently the
\emph{committed prefix}. It is negative. The next interval
$Y=(\ell,r]$ has \emph{incremental cost}
\[
                        D(Y)=P_r-P_\ell .
\]
When~$r<r^*$, Section~\ref{sec:state} gives
$D(Y)=r-\ell+|A_r\setminus A_\ell|$, exactly the work of the update.

\begin{lemma}[What a trial tells us]\label{lem:trial}
For every finite integer work budget~$B\ge1$,
\[
   \boxed{\Explore(Y,B)\ne\negative\quad\Longleftrightarrow\quad D(Y)>B.}
\]
The trial commits~$Y$ exactly when $D(Y)\le B$. It takes
$O(\min\{D(Y),B\})$ time including undo and makes no weight comparisons.
\end{lemma}
\begin{proof}
If the enlarged prefix is negative, the update finishes precisely
when its~$D(Y)$ units fit the budget, including equality. Otherwise
$D(Y)=+\infty$ and the reply is either $\positive$ or $\timeout$.
Both replies cause an undo. The time bound follows from
Section~\ref{sec:state}.
\end{proof}

Thus the deterministic algorithms need only distinguish a negative
reply from the other two. The quantity~$P_\ell$ is used for analysis.
A trial with $|Y|>B$ must time out, as insertion alone exceeds the budget.
With an unlimited budget the test
$\Explore(Y,\infty)\ne\negative$ simply asks whether~$Y$ contains~$e_{r^*}$.

\heading{Example}
Let $e_1=u\to v$, $e_2=s\to u$ and $e_3=v\to t$ in increasing
weight order. Commit~$e_1$. Now~$P_1=1$ and~$P_2=4$. Inserting~$e_2$ takes three units, one insertion and two inspections.
At budget 2 the trial times out and undoes its changes. At budget 3
it finishes exactly and keeps the update. The last edge has infinite
incremental cost, even though two units suffice to reach~$t$.

\begin{figure}[!t]
\centering
\begin{minipage}{\linewidth}
\hrule height .55pt
\vspace{4pt}
\begin{algorithm}[H]
\Routine{$\Scan((\ell,r],d,B)$}{
  \ForEach{$(u,v]$ in $\Partition_d((\ell,r])$, in order}{
    \lIf{$\Explore((u,v],B)\ne\negative$}{\Ret $(u,v]$}
  }
  \Ret $(r,r]$\;
}
\BlankLine
\Routine{$\IteratedScan(E)$}{
  $(\ell,r]\gets(0,m]$, \quad $d\gets1$\;
  \While{$r-\ell>1$}{
    $(\ell,r]\gets\Scan((\ell,r],d,\infty)$\;
    $d\gets\min\{2^d,\lceil\log m\rceil\}$\;
  }
  \Ret $w(e_r)$\;
}
\end{algorithm}
\vspace{2pt}
\hrule height .4pt
\end{minipage}
\caption{Ordered scanning and the $O(m\log^* n)$ algorithm $\IteratedScan$.}\label{fig:scan}
\end{figure}

\section{Iterated scanning}\label{sec:simple}

\subsection{Scanning subintervals in order}\label{sec:uses}

For $X=(\ell,r]$, $\Partition_d((\ell,r])$ lists just~$X$ if~$d=0$ or
$r-\ell=1$. Otherwise it computes $k\gets\Split((\ell,r])$ as in
Section~\ref{sec:basic}, then lists $\Partition_{d-1}((\ell,k])$ followed
by $\Partition_{d-1}((k,r])$. Each resulting interval~$Y$ satisfies
\begin{equation}\label{eq:terminal}
                     |Y|\le\left\lceil |X|/2^d\right\rceil .
\end{equation}
Generate the subintervals as needed, visiting the lighter half first.
At each level the intervals being split are disjoint subsets of~$X$.
Thus the sum of the input sizes of all calls to~$\Split$ is at most~$d|X|$. This bounds the partition time and the number of weight
comparisons up to constant factors. No array of~$2^d$ slots is needed.

On input $X=(\ell,r]$,~$\Scan$ in Figure~\ref{fig:scan} tests these pieces in order.
At finite budget~$B$ it returns the first~$Y$ with $D(Y)>B$.
At infinite budget it returns the piece containing~$e_{r^*}$.
It commits all earlier pieces. If no piece qualifies, it commits~$X$ and
returns~$(r,r]$.

\subsection{Choosing the partition depths}\label{sec:logstar}

$\IteratedScan$ in Figure~\ref{fig:scan} is a version of the algorithm of
Gabow and Tarjan~\cite{GT,CKTZZ}. Start with empty lists and only~$s$ marked.

Each round of $\IteratedScan$ keeps the interval containing~$e_{r^*}$ and commits exactly
the ranks before it. The depths start at $1,2,4,16,65536,\ldots$
until the cap, where every subinterval is a singleton. There are
$O(1+\log^* n)$ rounds, since $m\le n(n-1)$. Here~$\log^* n$ counts
the logarithms needed to reach a value at most one.

\heading{All partitions together take linear time}
Write~$X_i,d_i$ for the interval and split depth in round~$i$.
With $s_i=d_1+\cdots+d_i$ and~$s_0=0$,~\eqref{eq:terminal} gives
$|X_i|\le\lceil m/2^{s_{i-1}}\rceil\le 2m/2^{s_{i-1}}$ whenever
the round is needed. For~$i\ge2$ we have
\[
 d_i|X_i|\le 2^{d_{i-1}}\frac{2m}{2^{s_{i-1}}}
          =\frac{2m}{2^{s_{i-2}}}\le\frac{2m}{2^{i-2}} .
\]
Thus $\sum_i d_i|X_i|\le5m$. All median selections and partitions
together take~$O(m)$ time and comparisons~\cite{CKTZZ}.

\subsection{Where is the extra time spent?}\label{sec:repeat}

All negative trials together cost at most~$2m$ work units, since
their changes are permanent. There is precisely one positive trial
per round. A trial inserting~$a$ edges uses at most~$a+m$ units.
Even a trial inserting a single edge can inspect all~$m$ edges. Undo is proportional to the work of the trial.
This gives $O(m(1+\log^*n))$ deterministic time with~$O(m)$ weight
comparisons and space.

\heading{How the interval shrinks}
Take the 256 edges $s\to v_i$ of weights $i=1,\ldots,256$ and set~$t=v_6$. Each round begins with the prefix left by its predecessor.
\begin{center}
\small
\begin{tabular}{@{}crccc@{}}
\toprule
Round & Depth & Input & Returned interval & New $\ell$\\
\midrule
1 & 1 & $(0,256]$ & $(0,128]$ & 0\\
2 & 2 & $(0,128]$ & $(0,32]$ & 0\\
3 & 4 & $(0,32]$ & $(4,6]$ & 4\\
4 & 8 & $(4,6]$ & $(5,6]$ & 5\\
\bottomrule
\end{tabular}
\end{center}

All trials here simply insert and inspect edges out of~$s$. The sizes
of the subintervals containing rank 6 drop from 128 to 32 to 2 to 1.
Consequently, the positive trials are cheap in total. The next example
shows why the same argument fails in general.

\heading{How the same inspections can recur}
Take a directed path
\[
      s=v_0\longrightarrow v_1\longrightarrow\cdots
       \longrightarrow v_m=t .
\]
Give $v_0\to v_1$ weight~$m$, and $v_i\to v_{i+1}$ weight~$i$ for
$1\le i<m$. For both problems the last rank is the answer.
Each round scans up to its last subinterval. At this point every
edge outside that subinterval has been inserted permanently, yet
only~$s$ is marked. The positive trial inserts the remaining edges,
including the entrance $v_0\to v_1$. It must inspect all~$m$ edges
before it reaches~$t$. Undo removes all these new marks.

For $m=256$, the same depths $1,2,4,8$ as in the table give positive
trials on intervals of sizes $128,32,2,1$. Each of the four trials
inspects all 256 edges. Even the last singleton costs 257 units.

In general, for~$m$ a power of two, each round uses all its split
levels until a singleton is reached. The first~$i$ depths have sum
at most twice the uncapped~$i$th depth, so reaching~$\log m$ levels
takes $\log^*m-O(1)$ rounds. Thus this implementation can spend
$\Theta(m\log^* n)$ time on repeated inspections.

\heading{What a smaller budget could do}
A trial on just the entrance might be very expensive. Giving it a
small budget would detect this without traversing the entire path.
The difficulty is that many other entrances could also be expensive,
even though none reaches~$t$. The next algorithm allows a trial to
stop for either reason and decides where to spend a larger budget.

\begin{figure}[!t]
\centering
\begin{minipage}{\linewidth}
\hrule height .55pt
\vspace{4pt}
\begin{algorithm}[H]
\Routine{$\NestedScan(E)$}{
  $(\ell,r]\gets(0,m]$, \quad $h_0\gets1$, \quad $\Bmax\gets2^{\lceil\log(4m)\rceil}$\;
  \While{$r-\ell>1$}{
    $(\ell,r]\gets\Narrow(h_0,h_0,(\ell,r],\Bmax)$\;
    $h_0\gets 2h_0$\;
  }
  \Ret $w(e_r)$\;
}
\end{algorithm}
\vspace{2pt}
\hrule height .4pt
\end{minipage}
\caption{The $O(m\alpha(n))$ algorithm $\NestedScan$. Each round doubles the height.}\label{fig:nested}
\end{figure}

\section{Nested scanning}\label{sec:det}

Each round of $\IteratedScan$ can spend~$\Theta(m)$ time on a single
successful trial. In $\NestedScan$ we first use a smaller budget to
locate an expensive subinterval. We then spend a larger budget on that
subinterval alone. Applying this idea recursively gives the following bound.

\begin{theorem}[Deterministic search]\label{thm:det}
For either problem $\NestedScan$ and a final search find the optimum and a witness in
$O(m\alpha(n))$ worst-case time using~$O(m)$ weight comparisons and~$O(m)$ space.
\end{theorem}

Here~$\alpha$ is the inverse Ackermann function of Section~\ref{sec:gain}.
The algorithm never has to evaluate it.

\subsection{What are we looking for?}\label{sec:driver}

At a finite budget the scan in Section~\ref{sec:uses} stops at the first subinterval~$C$
that exceeds its budget. How small can we make~$C$? Small intervals
save work on the next search, but producing singletons everywhere
could take as many comparisons as sorting.

The procedure $\Narrow(h,h_0,X,B)$ takes the next nonempty interval
$X=(\ell,r]$. The round height is~$h_0\ge1$ and the current height is
$0\le h\le h_0$. We require~$B$ to be a power of two with
$B\ge2^{h_0}|X|$. Section~\ref{sec:gain} verifies this for every call.
Each trial has budget at most~$B$. There are two possible outcomes.
\begin{itemize}
\item It returns a nonempty $C\subseteq X$ with $D(C)>B$, committing
exactly the ranks of~$X$ before~$C$.
\item It commits all of~$X$ and returns the empty interval~$(r,r]$.
\end{itemize}

In both cases the returned left endpoint gives the new length of
the committed prefix. We measure~$D(C)$ after these commitments,
which together may cost more than~$B$. Section~\ref{sec:gain} bounds~$|C|$.

\heading{The main algorithm}
In Figure~\ref{fig:nested} each round starts with $h=h_0$. A recursive call
decreases~$h$ by one and keeps~$h_0$ fixed. The outer budget~$\Bmax$
is the smallest power of two at least~$4m$, so $4m\le\Bmax<8m$.
Since every finite prefix cost is less than~$2m$, we have
$D(C)>\Bmax$ exactly when~$C$ contains~$e_{r^*}$.

Start with empty lists and only~$s$ marked. No call can commit~$e_{r^*}$. Each round thus returns a subinterval containing~$e_{r^*}$,
and the next round keeps the commitments just made.

\questionheading{What does an empty result mean?}
A call can commit all of~$X$ even when $D(X)>B$. Take two disjoint
chains of 17 edges each. The next two edges join~$s$ to their
respective starts, and the last edge joins~$s$ to~$t$. Commit the
chains and let $X=(34,36]$ consist of the two entering edges.
Each costs 19 units, one insertion and 18 inspections. At $B=32$ a
scan of the singletons commits both and returns $(36,36]$, even
though $D(X)=38$. The budget limits each trial separately.

\subsection{From one scan to a sequence of scans}\label{sec:sequence}

At height zero we use~$\Scan$ from Section~\ref{sec:uses}. For the
moment leave the partition depth unspecified. Think of a scan as a
way of finding a small subinterval whose incremental cost exceeds a given
budget, or of committing the input if it finds no such subinterval.

\heading{Height one}
Suppose we want a subinterval with incremental cost exceeding 128. We could use a
single scan with budget 128. Instead, try three scans with budgets
$32,64,128$. Apply the first to~$X$, the second to the subinterval returned
by the first and the third to the subinterval returned by the second. Each
scan has a smaller interval to partition or the same interval with a larger
budget. Either way, the next scan can afford more levels of splitting.

If a scan commits its entire input, begin again at budget 32 on
\emph{all} the remaining ranks of~$X$. This includes any unexamined
part of a subinterval returned by an earlier scan. Stop when the last scan
returns a subinterval or when all of~$X$ has been committed.

\heading{An example of a restart}
Take 40 edges, in order of increasing weight. The first 34 form a
chain $v_0\to\cdots\to v_{34}$. The next five go from~$s$ to
$v_0,\ldots,v_4$, respectively. The last goes from~$s$ to~$t$.
After committing the first 32 edges we have $\ell=P_\ell=32$. Consider
$\Narrow(1,1,(32,40],128)$. The rule below gives the three budgets above.

All scans in this example partition down to singletons.
Ranks 33 and 34 cost one each. Rank 35 reaches the entire chain,
so its increase is $1+1+34=36$. This exceeds the first budget of 32,
so the first scan returns $(34,35]$. The second scan commits it at budget 64.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ccrrl@{}}
\toprule
Attempt & Input $Y$ & Budget $b$ & Entry $P_\ell$ & Effect of the recursive call\\
\midrule
1 & $(32,40]$ & 32 & 32 & Commit 33 and 34, return $(34,35]$\\
1 & $(34,35]$ & 64 & 34 & Commit 35 and return $(35,35]$\\
\midrule
2 & $(35,40]$ & 32 & 70 & Commit 36 through 39, return $(39,40]$\\
2 & $(39,40]$ & 64 & 78 & Return $(39,40]$\\
2 & $(39,40]$ & 128 & 78 & Return $(39,40]$\\
\bottomrule
\end{tabular}
\end{center}

The second attempt starts at rank 36 with budget 32. Its first four
edges each cost two. The edge to~$t$ then passes every test, so the
call returns $(39,40]$.

\questionheading{What pays for the first scan?}
On the first attempt the 36 units committed at budget 64 pay for
the preceding trial at budget 32. On the second attempt the final
tests of the three scans have total budget $32+64+128<2\cdot128$.
Each subinterval returned at budget $b<128$ is either committed
by the next scan, paying at least~$b$, or refined successfully at
budget~$2b$. In the latter case we can charge~$b$ to half of~$2b$.

\heading{Height two and beyond}
Now replace each scan by an entire height-one search. It too returns
a subinterval whose incremental cost exceeds its budget or commits its input.
This is all we used to justify the preceding step. Repeating this
substitution gives $\Narrow$ at arbitrary height. We next choose
how many searches to make and how rapidly their budgets should grow.

\subsection{Choosing the budgets}\label{sec:budgets}

Consider $\Narrow(h,h_0,X,B)$ with~$h>0$. Its direct recursive calls,
or \emph{children}, have height~$h-1$. Each attempt begins at a small
budget and increases it until it reaches~$B$ or a child commits its input.

\questionheading{How fast should the budgets grow?}
Suppose two consecutive children return subintervals. We want to
pay for the first child with a small fraction of the second child's
budget. Doubling the budget makes this fraction~$1/2$, as in
Section~\ref{sec:sequence}. Why might this be too much?

When a call returns a subinterval, its last child returns that same
subinterval at the same budget. Following last children down to a
scan, we may encounter the same budget at all~$h_0$ child depths.
Charging half at each depth would use up to~$h_0/2$ times this budget.
We therefore multiply the budget by~$2^{h_0}$ at each step. The total
fraction is then at most $h_0/2^{h_0}\le1/2$. Section~\ref{sec:account}
makes this argument precise and accounts separately for restarts.
The same multiplier applies throughout the round, even at height one.

\questionheading{How small should the first budget be?}
A smaller first budget~$b$ allows more increases. A larger ratio~$b/|X|$ allows a deeper partition in the first call. Balancing the
factors in
\[
                  \frac B{|X|}=\frac B b\cdot\frac b{|X|}
\]
would give $b=\sqrt{B|X|}$. We round this up just enough to reach~$B$ exactly by repeated multiplication by~$2^{h_0}$.

For any nonempty interval~$X$ define its \emph{log ratio} at budget~$B$ by
\[
                 d_B(X)=\left\lfloor\log\frac{B}{|X|}\right\rfloor .
\]
Write $\rounddown{z}{k}=k\lfloor z/k\rfloor$ for the largest multiple
of~$k$ at most~$z$. We can divide~$B$ by~$2^a$ and stay at or above
$\sqrt{B|X|}$ precisely when $2a\le d_B(X)$, for integer~$a$.
Choosing the largest such multiple of~$h_0$ gives the first budget
\[
                   b=\frac{B}{2^{\rounddown{d_B(X)/2}{h_0}}}.
\]
Thus at least half of the log ratio remains for the first child.
The code computes $d=d_B(X)$ once on entry and uses this same value
to initialize~$b$ on every attempt.

\questionheading{How deeply should a scan split?}
At height zero use~$2d$ levels. This takes $O(d|X|)=O(d2^{-d}B)$
partition time. If the scan returns~$C$ with at least two edges, then
$d_B(C)\ge3d$. Thus a first child starting with only half its
parent's log ratio more than recovers the loss. Section~\ref{sec:gain}
proves this tripling at every height.

\heading{Checking the example}
For $B=128$, $|X|=8$ and $h_0=1$ we get~$d=4$. The first budget is
$128/2^{\rounddown{2}{1}}=32$. It doubles to 64 and then 128.
The first scan has log ratio 2, so four levels suffice for singletons.

\begin{figure}[!t]
\centering
\begin{minipage}{\linewidth}
\hrule height .55pt
\vspace{4pt}
\begin{algorithm}[H]
\Routine{$\Narrow(h,h_0,(\ell,r],B)$}{
  $d\gets\lfloor\log(B/(r-\ell))\rfloor$\;
  \lIf{$h=0$}{\Ret $\Scan((\ell,r],2d,B)$}
  \While{$\ell<r$}{
    $r'\gets r$\;
    $b\gets B/2^{\rounddown{d/2}{h_0}}$\;
    \While{\textnormal{true}}{
      $(\ell,r']\gets\Narrow(h-1,h_0,(\ell,r'],b)$\;
      \lIf{$\ell=r'$}{\BreakLoop}
      \lIf{$b=B$}{\Ret $(\ell,r']$}
      $b\gets 2^{h_0}b$\;
    }
  }
  \Ret $(r,r]$\;
}
\end{algorithm}
\vspace{2pt}
\hrule height .4pt
\end{minipage}
\caption{Narrowing an interval. A restart restores~$r'$ to~$r$ and keeps the new~$\ell$.}\label{fig:narrow}
\end{figure}

\subsection{One recursive procedure}\label{sec:narrow}

In Figure~\ref{fig:narrow},~$\ell$ is the length of the committed prefix,~$r$ is the fixed right endpoint of the input and~$r'$ is the right
endpoint of the interval currently being examined. The arguments are
passed by value. The child returns both endpoints of its result.

Each pass through the outer loop is an \emph{attempt}. It starts
with the whole remaining interval~$(\ell,r]$. Whenever a child returns
a nonempty interval, the parent either returns it at the final budget
or examines it more closely at the next budget.

\heading{Where to restart}
When a child commits its entire input, the returned endpoints coincide.
The~$\mathbf{break}$ exits the inner loop. The next attempt keeps the new~$\ell$ and restores~$r'$ to~$r$. In Section~\ref{sec:sequence} the first child
returns $(34,35]$ and the second returns $(35,35]$. The parent now
starts the next attempt on $(35,40]$. Resetting the right endpoint takes
constant time, since a split rearranges entries only inside its input.

If the first budget is already~$B$, there is just one child. Even
for a singleton we must descend until a scan tests the edge, since
a small-budget call may have to commit its only edge.

\begin{lemma}[Correctness of narrowing]\label{lem:correct}
Every call satisfies the specification in Section~\ref{sec:driver}.
\end{lemma}
\begin{proof}
Induct on~$h$. At height zero the claim follows from~$\Scan$ and
Lemma~\ref{lem:trial}. Each attempt starts with all remaining ranks of
the input. By induction a nonempty result~$(\ell,r']$ follows the
new committed prefix and has incremental cost greater than~$b$.
It is therefore a valid input to the next child, or the required
result if~$b=B$.

An empty result advances~$\ell$ to the end of the child's nonempty
input. Thus each interrupted attempt strictly advances~$\ell$.
Every attempt is finite because the budgets increase up to~$B$.
The outer loop ends with~$\ell=r$ exactly when the entire input has
been committed.
\end{proof}

\questionheading{Which ranks can we pass?}
Suppose some~$e_i\in X$ with~$i\le r^*$ has $P_i-P_{i-1}>B$.
The call cannot commit~$e_i$. Every commitment adds at most
its test budget, which is at most~$B$. Thus the returned subinterval
either contains~$e_i$ or lies entirely before it. The latter can
happen because several smaller increases may together exceed~$B$ within
one earlier subinterval.

\subsection{A run from the beginning}\label{sec:trace}

Take $m=2^{11}=2048$. Let ranks $1,\ldots,m-2$ form a chain
$v_0\to\cdots\to v_{m-2}$. The last two edges are $s\to v_0$ and~$s\to t$, in that order. For either problem $r^*=m$ and $\Bmax=8192$.
An edge of the chain costs just one unit when inserted before its
entrance. The entrance itself costs one insertion and~$m-1$
inspections, a total of $m=2048$ units. The last edge has infinite
increase under our convention.

\heading{Round 1}
With $h_0=1$, $\Bmax/m=4$ gives~$d=2$. The first budget is
$8192/2^{\rounddown{1}{1}}=4096$. Thus there are two scans.
\begin{center}
\small
\begin{tabular}{@{}crrrl@{}}
\toprule
Input & Budget & Log ratio & Split depth & Returned subinterval\\
\midrule
$(0,2048]$ & 4096 & 1 & 2 & $(1536,2048]$\\
$(1536,2048]$ & 8192 & 4 & 8 & $(2046,2048]$\\
\bottomrule
\end{tabular}
\end{center}
The first scan commits three subintervals of 512 edges. The second commits
255 subintervals of two. The prefix now has length and prefix cost 2046.

\heading{Round 2}
Now $h_0=2$, $|X|=2$ and $d=12$. We start at
$8192/2^{\rounddown{6}{2}}=128$ and multiply by four each time.
The following table lists the calls at height one made by the root.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}clrl@{}}
\toprule
Attempt & Input & Budget & Outcome\\
\midrule
1 & $(2046,2048]$ & 128 & Return $(2046,2047]$\\
1 & $(2046,2047]$ & 512 & Return $(2046,2047]$\\
1 & $(2046,2047]$ & 2048 & Commit 2047, return $(2047,2047]$\\
\midrule
2 & $(2047,2048]$ & 128, 512, 2048, 8192 & Return $(2047,2048]$ each time\\
\bottomrule
\end{tabular}
\end{center}
The work required by the entrance is exactly 2048. Consequently
the third call commits the edge. The attempt ends immediately,
without a call at budget 8192. We now have $\ell=2047$ and
$P_\ell=2046+2048=4094$.

\heading{Looking inside the third call}
Its input is the single entrance, its budget is 2048 and its height
is one. Since~$h_0=2$ the multiplier is still four. Here~$d=11$
and $\rounddown{11/2}{2}=4$. Thus the three scans use budgets
$128,512,2048$. The first two time out and undo their changes.
The last scan finishes exactly at its budget and commits the
entrance. The call returns the empty interval $(2047,2047]$.

The parent still has one edge left. It restarts at budget 128 on
rank 2048. This edge reaches~$t$ and all four calls return it. The
algorithm returns its weight. A singleton returned at a small budget
need not be the answer.

\questionheading{How much can one extra level buy?}
For comparison, take the star $s\to v_i$ with weights $i=1,\ldots,2048$
and $t=v_{512}$. Consider $X=(0,512]$, $B=8192$ and~$h_0=1$.
A single base call has~$d=4$ and splits to depth eight, returning
$(510,512]$. At height one the first budget is 2048. Four levels
leave $(480,512]$. Doubling the budget to 4096 while reducing the
size by a factor of 16 raises the log ratio from 2 to 7. The second
scan isolates rank 512 and the last confirms it. The total size of
the inputs to~$\Split$ is $4\cdot512+5\cdot32=2208$, compared with
$8\cdot512=4096$ at height zero.

\section{How much does one call narrow the interval?}\label{sec:gain}

Suppose $\Narrow(h,h_0,X,B)$ returns~$C$. If~$C$ is empty the entire
input was committed. If $|C|=1$ there is nothing left to split.
We therefore study the case $|C|\ge2$. We compare the log ratios
of the input and output at the \emph{same} budget~$B$,
\[
  d_B(X)=\left\lfloor\log\frac B{|X|}\right\rfloor,\qquad
  d_B(C)=\left\lfloor\log\frac B{|C|}\right\rfloor .
\]
An increase of one in the log ratio halves the upper bound on the
interval size. Indeed $|C|\le B/2^{d_B(C)}$.

\heading{Passing from parent to child}
Every child has input $Y\subseteq X$ and budget~$b$ at least the first
budget of the attempt. Even after a restart,
\begin{equation}\label{eq:ratio}
 d_b(Y)\ \ge\ d_B(X)-\rounddown{d_B(X)/2}{h_0}\ \ge\ \tfrac12 d_B(X).
\end{equation}
Suppose a round starts with log ratio at least~$2h_0$. Each call in
the round then has log ratio at least~$h_0$. To see this, apply
\eqref{eq:ratio} whenever the parent has log ratio at least~$2h_0$.
Below~$2h_0$ the rounded exponent is zero and the child inherits the
full budget. Since~$\Bmax$ is a power of two and the exponent removed
never exceeds~$\log B$, all budgets are integer powers of two.

\heading{Passing from one child to the next}
When a child returns a nonempty interval~$Y$ at budget~$b$, the next
child in the same attempt, if any, receives exactly~$Y$. The budget
increase alone adds~$h_0$ to the log ratio,
\[
                     d_{2^{h_0}b}(Y)=d_b(Y)+h_0 .
\]

\begin{lemma}[Tripling]\label{lem:tripling}
Let~$B$ be a power of two. If $\Narrow(h,h_0,X,B)$ returns~$C$ with $|C|\ge2$, then
\[
                          d_B(C)\ge3d_B(X).
\]
\end{lemma}
\begin{proof}
Induct on~$h$. For~$h=0$ the scan splits to depth $2d_B(X)$.
The bound $B/2^{d_B(X)}$ on~$|X|$ is a power of two. Each level
halves this bound until it reaches one, even when the interval size
is odd. Since $|C|\ge2$, we get $|C|\le B/2^{3d_B(X)}$.

For~$h>0$ consider the last attempt. Earlier attempts can only
shorten its input. Every child in this attempt returns an interval
containing~$C$, so the induction hypothesis applies to each one.
A sole child inherits the full budget and gives the claim directly.
Otherwise the first child starts with log ratio at least $d_B(X)/2$.
Each child at least triples the ratio and it increases between
children. The first two therefore suffice, since
\[
                  d_B(C)\ge 3\cdot3\cdot d_B(X)/2\ge 3d_B(X). \qedhere
\]
\end{proof}

\heading{Why nesting helps}
After the first child has recovered the loss in~\eqref{eq:ratio}, we
can apply the entire improvement of the preceding height repeatedly.
Each increase of~$2h_0$ in the input log ratio permits one more child
in the last attempt.
This is the source of the Ackermann bound.

\subsection*{Ackermann's function and its inverse}

We use Tarjan's definition~\cite[pp.~25--26]{Tarjan}, with an auxiliary
column zero. For integers~$j\ge0$ and~$k\ge2$ put
\begin{equation}\label{eq:ackermann}
 A(1,j)=2^j,\qquad A(k,0)=2,\qquad
 A(k,j+1)=A(k-1,A(k,j)).
\end{equation}
Thus $A(k,1)=A(k-1,2)$ for~$k\ge2$, as in Tarjan's definition.
For instance, row two begins $2,4,16,65536$. Each row at least
doubles at every step. This holds for row one, and if it holds for
row~$k-1$, then $A(k-1,v)\ge2^v\ge2v$. Taking $v=A(k,j)$ gives
$A(k,j+1)\ge2A(k,j)$. Also $A(k+1,j-1)\ge j$ for~$j\ge1$, so $A(k+1,j)\ge A(k,j)$.

For $m\ge n\ge1$ define
\begin{equation}\label{eq:inverse}
 \alpha(m,n)=\min\{k\ge1:A(k,\lfloor m/n\rfloor)>\log n\},
 \qquad \alpha(n)=\alpha(n,n).
\end{equation}
For $m=n-1$ we use $\alpha(m,n)=\alpha(n,n)$.

\begin{lemma}[Ackermann growth]\label{lem:gain}
Suppose $\Narrow(h,h_0,X,B)$ returns~$C$ with $|C|\ge2$.
If~$h\ge1$ and $d_B(X)\ge2h_0$, then
\[
 \boxed{\displaystyle d_B(C)\ \ge\
     2h_0\, A\!\left(h,\left\lfloor\frac{d_B(X)}{2h_0}\right\rfloor\right).}
\]
\end{lemma}

Equivalently, for any positive integer~$q$, an input log ratio of at
least~$2h_0 q$ guarantees an output log ratio of at least $2h_0 A(h,q)$.
For example, at height two an input of three units of~$2h_0$ gives
at least $A(2,3)=65536$ such units unless the call has already
committed its input or isolated a single edge.

\begin{proof}
We prove this equivalent statement by induction on~$h$. Suppose
$d_B(X)\ge2h_0 q$. Since $\rounddown{d_B(X)/2}{h_0}\ge h_0 q$, the
last attempt has at least~$q$ budget increases, hence at least~$q+1$
children. Each returns an interval containing~$C$.

The first child starts with log ratio at least~$h_0$ by~\eqref{eq:ratio}.
It ends with at least~$3h_0$ by Lemma~\ref{lem:tripling}. The budget
increase brings the ratio to at least~$4h_0$. We still have at least~$q$
children, starting with two units of~$2h_0$.

If~$h=1$, each remaining child at least doubles the ratio by
Lemma~\ref{lem:tripling}. Hence
\[
 d_B(C)\ge2h_0\,2^q=2h_0 A(1,q).
\]
If~$h\ge2$, start with the lower bound $A(h,0)=2$ in these units.
Whenever the bound is~$A(h,i)$, the next child raises it by induction to
\[
                         A(h-1,A(h,i))=A(h,i+1).
\]
The ratio only increases between children. After~$q$ such steps we
have at least $A(h,q)$ units, as required.
\end{proof}

\heading{The number of rounds}
Initially $d_{\Bmax}(E)=2$ and~$h_0=1$. By Lemma~\ref{lem:tripling}
the log ratio at least triples between rounds while~$h_0$ doubles.
Thus each round starts with log ratio at least~$2h_0$, as promised.
We need only~$q=1$ in Lemma~\ref{lem:gain}. Once
$h_0\ge\max\{2,\alpha(n)\}$, a result of size at least two would imply
\[
 d_{\Bmax}(C)\ge2h_0 A(h_0,1)\ge4\lceil\log n\rceil
                  \ge2+\lceil\log m\rceil=\log\Bmax,
\]
since $A(h_0,1)>\log n$ and $m<n^2$. This forces $|C|\le1$.
By doubling, the heights tried sum to~$O(\alpha(n))$.

\section{Accounting for all the calls}\label{sec:account}

Only the base calls scan subintervals. Trials returning $\negative$ cost
at most~$2m$ units in total, all for permanent updates. In a scan returning
a subinterval there is also one trial to undo. We first pay for all such
trials, then for the partitions, including those in unsuccessful scans.

\subsection{Paying for the trials that undo their changes}\label{sec:local}

In the tree of recursive calls, call an invocation \emph{successful} if its result is nonempty and
\emph{unsuccessful} if its result is empty. A successful call may be
working entirely below the answer. Let~$\sigma$ be the sum of the budgets
of the successful base calls in one round. This pays for all their
last trials by Lemma~\ref{lem:trial}.

\begin{lemma}\label{lem:expanded}
Let~$\tau$ be the sum of the budgets of successful children whose
immediate next sibling is unsuccessful. Then
\[
                  \sigma\le \Bmax+\frac{h_0}{2^{h_0}}\sigma+\tau,\qquad \tau\le h_0 \Bmax .
\]
In particular $\sigma=O(h_0 \Bmax)$.
\end{lemma}
\begin{proof}
Every successful nonbase call returns exactly the subinterval returned
by its last child, at the same budget. Link it to that child. These
links partition the successful calls into disjoint chains, each ending
at a successful base. One chain starts at the root, of budget~$\Bmax$. Every other head is a successful child with a next sibling.
A child returning a subinterval at budget~$b$ below its parent's final budget is followed
by a call at~$2^{h_0} b$. A child returning a subinterval at the final budget
ends the parent immediately and is linked to it. Thus
\begin{equation}\label{eq:cancel}
         \sigma=\Bmax+\sum_{\text{successful children with a next sibling}} b ,
\end{equation}
where~$b$ is the child's budget. Each chain contains at most~$h_0$
nonroot calls, all of the same budget. Consequently the budgets of
all successful nonroot calls sum to at most~$h_0 \sigma$.

Consider a term~$b$ in~\eqref{eq:cancel}. Its next sibling processes
the returned subinterval~$C$ at budget~$2^{h_0} b$.
\begin{itemize}
\item If the sibling succeeds, charge~$b$ to the fraction~$2^{-h_0}$
of its budget. Each sibling receives at most one such charge.
The sum of these terms is at most $h_0 \sigma/2^{h_0}$.
\item If the sibling fails, it commits~$C$ in full. The prefix cost
increases by $D(C)>b$. Such siblings at any one depth commit
disjoint intervals, of total increase less than~$\Bmax$. Summing over
the~$h_0$ child depths gives $\tau\le h_0 \Bmax$.
\end{itemize}
Adding these bounds proves the inequality. Since $2^{h_0}\ge2h_0$,
we obtain $\sigma\le2(\Bmax+\tau)$.
\end{proof}

\heading{Example}
In Section~\ref{sec:sequence} the first 32 contributes to~$\tau$, paid
by the 36 units committed at the next scan. The 32 and 64 in the
second attempt are charged to the following 64 and 128. The last
128 is the budget of the local root. Thus the four successful scans
have total budget $128+32+32+64=256$.

\subsection{Pairing unsuccessful scans with successful ones}\label{sec:directwork}

A scan can partition its whole input and still return an empty interval.
The following observation lets us account for all partitions using
only the successful scans we have already counted.

\begin{lemma}\label{lem:pair}
Each unsuccessful base call can be paired with a distinct successful
base call. If the latter has input of size~$s$ and budget~$b$,
the former has input size at most~$s$ and budget at most~$2^{h_0} b$.
\end{lemma}
\begin{proof}
Start at an unsuccessful base. Whenever the current call was the
first child of an attempt, move to its parent. That child committed
the entire remaining suffix, so its parent also failed. The root
succeeded. We must therefore stop at a failed child immediately
preceded by a successful sibling of some budget~$b$.

Follow that sibling's chain in the proof of Lemma~\ref{lem:expanded}
to its successful base. The subinterval returned by this base was the
input of the failed child, whose budget was~$2^{h_0} b$. Descending from
that child to our original base can only decrease size and budget.
This proves both bounds.

The pairing is injective. A parent has at most one failed child
that starts an attempt, since this failure ends the parent.
Thus the upward paths from different failed bases cannot meet.
The preceding siblings head distinct chains, so they lead to
different successful bases.
\end{proof}

\heading{Example}
In the first attempt of Section~\ref{sec:sequence}, the scan at
budget 64 commits rank 35 and returns~$(35,35]$. Its partner is the
scan at budget 32 that returned $(34,35]$. The failed scan has twice
the budget, but only one edge to consider instead of eight.

\begin{lemma}\label{lem:directwork}
A round takes $O(h_0 \Bmax)$ time. If~$u$ is the smallest log ratio of
any base in the round, the cost of all partitions and control is
$O(h_0 u2^{-u} \Bmax)$. Only partitions compare weights.
\end{lemma}
\begin{proof}
For a successful base let $\delta=\lfloor\log(b/s)\rfloor$.
Its partition cost is $O(\delta s)=O(\delta 2^{-\delta}b)$.
If it has a partner, let $s',b',\delta'$ be the corresponding quantities for that scan.
By Lemma~\ref{lem:pair},~$s'\le s$ and~$b'\le 2^{h_0}b$.
If $\delta'\le2\delta$, then $\delta's'\le2\delta s$.
Otherwise use that~$z2^{-z}$ is nonincreasing for integers~$z\ge1$
and~$\delta\ge h_0$ to obtain
\[
 \delta's'\le\delta'2^{-\delta'}b'
 \le 2\delta\,2^{-2\delta}2^{h_0}b\le2\delta\,2^{-\delta}b .
\]
Every call lies on a path to some base, each such path has~$h_0+1$
calls, and by the pairing there are at most twice as many bases
as successful ones. Each loop iteration invokes a child. Since
$\delta s\ge h_0$ for every successful base, the same sum covers the
control overhead.

Now $\delta2^{-\delta}b\le u2^{-u}b$. Summing over
successful bases gives $O(u2^{-u}\sigma)=O(h_0 u2^{-u} \Bmax)$.
The trials take $O(\Bmax+\sigma)=O(h_0 \Bmax)$ time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det}]
By Lemma~\ref{lem:correct} each round retains the answer. The heights
sum to $O(\alpha(n))$ by Section~\ref{sec:gain}. Since~$u\ge h_0$,
partition and control costs sum to $O(\Bmax\sum_{j\ge1}j^2 2^{-j})=O(m)$.
Reuse the arrays, log and queue of Section~\ref{sec:rand} and the linear
selection workspace. We need $O(h_0+1)$ words for $\Narrow$ and
$O(1+\log m)$ for the one active partition stack. Since~$B$ is a power of two,
$d_B(X)=\log B-\lceil\log |X|\rceil$. Tabulating rounded logarithms up
to~$\Bmax$ takes~$O(m)$ time and space. The powers of two in the budget
updates require only shifts. Initialization and witness recovery take~$O(m)$ time.
\end{proof}

\subsection{What if we limit the height?}\label{sec:fixed}

We can see the effect of nesting by changing just one line in the
procedure $\NestedScan$ of Figure~\ref{fig:nested}. The procedures~$\Scan$ and
$\Narrow$ stay exactly the same. Write~$\log^{**} n$ for the number
of times we apply the whole function~$\log^*$ to~$n$ to reach a value
at most one.

\begin{corollary}\label{cor:heights}
The following three schedules give the stated deterministic worst-case
times for both problems. All use~$O(m)$ weight comparisons and space.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Height update & Heights & Time\\
\midrule
$h_0\gets1$ & $1,1,1,1,\ldots$ & $O(m(1+\log^* n))$\\
$h_0\gets\min\{2,2h_0\}$ & $1,2,2,2,\ldots$ & $O(m(1+\log^{**} n))$\\
$h_0\gets2h_0$ & $1,2,4,8,\ldots$ & $O(m\alpha(n))$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
The third row is Theorem~\ref{thm:det}. In the first two rows a
round takes $O(\Bmax)$ time. By Lemma~\ref{lem:tripling} its starting
log ratio at least triples from one round to the next. From round
two on,~$h_0$ is fixed at one or two. For such a round on~$X$,
let~$q$ count the budget increases in the last attempt of its root,
\[
                   q=\left\lfloor\frac{d_{\Bmax}(X)}{2h_0}\right\rfloor .
\]
We have~$q\ge1$. If a next round exists, its corresponding count
is at least $A(h_0,q)$ by Lemma~\ref{lem:gain}. At height one this
means growth to at least~$2^q$. At height two, $A(2,0)=2$ and
$A(2,q+1)=2^{A(2,q)}$, so $\log^* A(2,q)=q+1$.

At each height, after at most one more round the count is at least
two. It never exceeds $(1+\lceil\log m\rceil)/2\le n$, since every
round starts with at least two candidates. Going backwards, the
preceding count is bounded by the logarithm of the current count at
height one and by its iterated logarithm at height two. The respective
numbers of rounds are therefore $O(1+\log^* n)$ and $O(1+\log^{**}n)$.

For comparisons we must allow many rounds at the same height.
Put $d=d_{\Bmax}(X)$. Each descent retains at least half of the
log ratio by~\eqref{eq:ratio}, so $u\ge d/4$ in Lemma~\ref{lem:directwork}.
For~$d\ge8$ the cost of partitioning in a round is
$O(\Bmax d 2^{-d/4})$. The starting log ratios are distinct positive
integers. The series converges, and the first two rounds add only
$O(\Bmax)$. Space is unchanged.
\end{proof}

The first row recovers the time bound of $\IteratedScan$
by a different algorithm. Height one lets us repeat an ordinary
scan at increasing budgets. Height two lets us repeat that entire
sequence on successively smaller subintervals. Increasing the height
continues the same process without selecting a bound in advance.

For dense graphs one can interleave the algorithm with the
$O(m+n\log n)$ algorithm of Gabow and Tarjan~\cite{GT}, stopping
as soon as one finishes. This gives $O(m+\min\{m\alpha(n),n\log n\})$
time. The comparison bound above refers to our algorithm run on its own.

\section{Concluding remarks}\label{sec:conclude}

\questionheading{Can we have both running time guarantees?}
Run~$\Search$ and $\NestedScan$ in parallel. On a single processor, keep
separate working copies and alternate elementary steps until one
algorithm finishes. If the running times on the given input are~$T_R$ and~$T_D$, this costs at most $2\min\{T_R,T_D\}$ steps, apart
from linear initialization and witness recovery. Both answers are
correct. The expected time is~$O(m)$, the worst-case time is
$O(m\alpha(n))$, and the space is~$O(m)$. No estimate of~$\alpha(n)$
or of the constants in the time bounds is needed.

\questionheading{Can we also guarantee~$O(m)$ comparisons on every run?}
Yes. Change just the scale of the random budget in Section~\ref{sec:rand}.
At depth~$j$ of~$\Search$, starting at depth zero, use
\[
               B=a_j4^J,\qquad
               a_j=\left\lceil m/2^{\lfloor j/2\rfloor}\right\rceil .
\]
Here~$J$ has the same distribution as before. The initial budget~$a_j$ is at least the number of edges in the trial. The proof of
Lemma~\ref{lem:timeouts} works with~$a_j$ in place of~$a$. If~$c\le a_j$
there is no timeout. By Lemma~\ref{lem:nesting} at most one positive
trial occurs at each depth. The expected contribution of its finishing
outcomes is at most $\sqrt{2ma_j}$. Summing over
$j<\lceil\log m\rceil$ gives~$O(m)$, so the expected time is still linear.

To count comparisons, charge each split to its trial. The splits for
finished negative trials cost~$O(m)$ altogether, since their lighter
halves are committed. Those for positive trials also cost~$O(m)$ by
nesting. It remains to count splits for negative trials that time out.
At depth~$j$ their trial intervals are disjoint. Each has incremental
cost greater than~$a_j$ and their costs sum to at most~$2m$, since
they all precede~$e_{r^*}$. There are at most~$2m/a_j$ such trials.
Their parent intervals have size at most~$\lceil m/2^j\rceil$, so
their splits take
\[
          O\left(\sum_{0\le j<\lceil\log m\rceil}
                   \frac{2m}{a_j}\left\lceil\frac m{2^j}\right\rceil
            \right)=O(m)
\]
comparisons on every run. Interleaving this variant with the deterministic
algorithm preserves the comparison bound.

\questionheading{Can we do better deterministically?}
Can we find the bottleneck in $o(m\alpha(n))$ time, or even in
linear time? Appendix~\ref{sec:oracle} shows a limitation of algorithms
that see only the answers to prefix tests. Even saving all work at
each individual right endpoint does not suffice in that model.

A graph search learns more. Consider the path in
Section~\ref{sec:repeat}. Its first successful trial discovers
a path whose heaviest edge is the entrance. Every later trial
containing that edge is known to be feasible. We can test membership
in constant time by updating inverse array positions during splits.

More generally, when a trial marks a vertex, record the heaviest
edge on its discovery path. Use a null record for an old mark.
The first step to a new vertex uses a trial edge, and every old
edge is lighter than every trial edge. Thus an old edge need only
copy the record. Only a trial edge can require a comparison.
Even a timeout can leave a path certificate for each vertex it
reached. How can we use these certificates at \emph{different}
thresholds while bounding the total cost of revisiting old edges?

\questionheading{Does higher density help?}
Can we achieve $O(m\alpha(m,n))$ deterministic time, with $\alpha(m,n)$
as in~\eqref{eq:inverse}? On the full input $d_{\Bmax}(E)=2$ regardless
of the density. It would suffice to find in deterministic linear time
an interval of at most~$n$ edges containing~$e_{r^*}$ and commit all
earlier ranks.

Indeed, let $q=\max\{1,\lfloor m/n\rfloor\}$. Keep~$\Bmax$ based on the
original~$m$. The initial interval~$X$ would have
$d_{\Bmax}(X)\ge2+\lfloor\log q\rfloor$. Write $d=d_{\Bmax}(X)$.
If another round is needed, the first two children in the proof of
Lemma~\ref{lem:tripling} give an output log ratio at least~$9d/2$.
Thus the round at height two starts with at least~$4d$ and, by
Lemma~\ref{lem:gain}, either finishes or leaves a log ratio of at least
\[
                       4 A(2,d)\ge4\cdot2^d\ge8q.
\]
The height-four round therefore starts with at least~$2h_0 q$.
Tripling preserves this bound as the height doubles. As soon as
$h_0\ge\alpha(m,n)$ as well, $A(h_0,q)>\log n$, and the last argument
in Section~\ref{sec:gain} applies with~$q$ in place of one.
Section~\ref{sec:account} would then give the desired time bound.
We do not know how to find such an initial interval in linear time.

\section*{AI disclosure}
\phantomsection\addcontentsline{toc}{section}{AI disclosure}
OpenAI's ChatGPT and Codex contributed substantially to the design and
analysis of the algorithms and to the proof of the lower bound. They
generated most of the manuscript and wrote and ran computational checks.
The author posed the research questions and proposed the interval model
in Appendix~\ref{sec:oracle}. The author shaped the presentation to a large
extent, guiding the organization of the paper, the choice of notation
and the formulation of the pseudocode and proofs through successive drafts.

\begingroup\small
\phantomsection
\endgroup

\clearpage
\appendix
\setlength{\headheight}{13pt}
\setlength{\headsep}{14pt}
\addtolength{\topmargin}{-27pt}
\pagestyle{appendix}
\section{How much can one learn from prefix tests alone?}\label{sec:oracle}

How much can a search learn if it sees only comparisons and the
results of prefix tests? We start with interval splits, then allow
arbitrary comparisons and credit for unfinished work. Finally we
characterize the prefix costs that occur in graphs.

\subsection{The interval model}\label{sec:intervalmodel}

There are~$m$ labeled items with distinct keys. Their order is unknown.
For some $1\le r^*\le m$ the hidden prefix costs satisfy
\[
 P_0=0,\quad \delta_i=P_i-P_{i-1}\in\{1,2,\ldots\}\quad(1\le i<r^*),
 \quad P_{r^*-1}\le3m,\quad P_i=+\infty\quad(i\ge r^*).
\]
The order and the costs by rank can be chosen independently. We seek
the \emph{label} of the item of rank~$r^*$. The algorithm maintains
\[
                     E_\ell\mid X_1,X_2,\ldots,X_q .
\]
Here $E_\ell=(0,\ell]$ is the \emph{committed prefix}, with~$\ell<r^*$.
The remaining intervals are in rank order. The items within each
interval are unordered. Initially~$\ell=0$ and $X_1=(0,m]$.

\begin{itemize}
\item \textbf{Interval split.} For any integer $u<z<v$, replace
$X_i=(u,v]$ by~$(u,z]$ and~$(z,v]$ at cost~$v-u$. The split reveals only
the two sets of labels. A \emph{median split}
chooses $z=\lfloor(u+v)/2\rfloor$, as in $\Split((u,v])$ in Section~\ref{sec:basic}.
\item \textbf{Examine.} For $X_1=(\ell,r]$, choose an integer budget
$1\le B\le3m$. Does $D=P_r-P_\ell$ exceed~$B$? On~$\yes$ nothing
changes. On~$\no$ the algorithm learns~$D$ and commits~$X_1$, setting~$\ell\gets r$. The price is $\min\{B,D\}$. If $B<|X_1|$, the
algorithm can infer~$\yes$ for free.
\end{itemize}

A~$\yes$ may mean that~$D$ is finite but too large, or that~$X_1$
contains rank~$r^*$. At $B=3m$ only the latter is possible.
The algorithm can remember its history. All other computation is
free. It cannot see inside a test or observe its elapsed time.

\begin{theorem}\label{thm:interval}
In the interval model the deterministic worst-case cost is
$\Theta(m\alpha(m))$. A Las Vegas algorithm has expected cost~$O(m)$
on every input. For both upper bounds it suffices to split~$X_1$
at its median.
\end{theorem}

\heading{Upper bounds}
Use~$\Search$ of Section~\ref{sec:rand} with fresh independent draws.
Recurse on the lighter half on~$\yes$ and examine singletons at budget~$3m$. Cap all budgets at~$3m$. For a trial on~$a$ items put~$c=D$
if negative and $c=3m$ if positive. The price is $\min\{c,a4^J\}$.
It covers the split up to a constant factor since it is at least~$a$.
Commitments cost at most~$3m$ in total and the last singleton costs
at most~$3m$. The finishing contribution of a positive trial is at
most~$\sqrt{3ma}$ in conditional expectation. Nesting gives the bound.

Use $\NestedScan$ of Section~\ref{sec:driver} with the same~$\Bmax$,
capping only actual examinations at~$3m$. For~$m\ge2$ the argument of
Section~\ref{sec:gain} applies with~$m$ in place of~$n$. Once
$h_0\ge\max\{2,\alpha(m)\}$, Lemmas~\ref{lem:tripling} and~\ref{lem:gain} force a singleton
since $2h_0 A(h_0,1)>4\log m\ge\log\Bmax$.
After a restart a base input~$X$ may span several intervals. Apply~$2d$ levels of median splits separately to each, lazily from left to
right, with $d=d_B(X)$. This costs at most~$2d|X|$ and gives pieces
of size at most $\lceil |X|/2^{2d}\rceil$. The same bounds therefore
apply without merging any uncommitted intervals.

\subsection{How much can splitting reveal?}\label{sec:entropy}

For the lower bound we can fix the key order in advance. The algorithm
has to pay for a split even if it guesses the outcome. We will leave
the answer rank undecided.

Fix an integer~$c\ge2$. We show that a total cost of~$cm$ is
insufficient for all sufficiently large~$m$, quantifying the required
size in Section~\ref{sec:finish}. Divide lengths, increments, budgets
and prices by~$m$. A rank now has length~$1/m$ and the total available
cost is~$c$. All logarithms are binary.

For analysis, retain the individual intervals already absorbed into
the committed prefix. Over these and the remaining intervals put
\[
                       \Phi=\sum_I |I|\log(1/|I|),
\]
where~$|I|$ now denotes normalized length. Initially $\Phi=0$.
A commitment leaves~$\Phi$ unchanged. Splitting an interval of
length~$a$ in proportions $p,1-p$ increases~$\Phi$ by
\[
        a\bigl(p\log(1/p)+(1-p)\log(1/(1-p))\bigr)\le a .
\]
The right side is precisely the price of the split. Equality holds
for a split into equal halves. Thus if the lengths committed so far
are $\lambda_1,\lambda_2,\ldots$, then
\begin{equation}\label{eq:entropy}
                     \sum_i \lambda_i\log(1/\lambda_i)\le c .
\end{equation}
In fact we need only a bound of~$2c$. Put $k=16c$. For every integer~$z\ge k$, the total length committed in intervals shorter than
\[
                          \tau=2^{-kz}
\]
is at most $2c/(kz)\le1/(4z)$. This statement holds as long as
splits alone have cost at most~$c$.

\subsection{Keeping the answer undecided}\label{sec:deposits}

Give each rank a baseline increment of~$1/m$. A \emph{deposit} adds
a nonnegative multiple of~$1/m$ to the first uncommitted rank.
When we answer~$\no$ we reveal the exact sum and freeze the increments
in that interval.

The adversary answers examinations of short intervals using the current
increments. Even if the algorithm commits every such interval, it
advances only a short distance.
On a longer interval we can answer~$\yes$ and decide later where the
extra cost lies. This creates an obligation. For a normalized budget~$b$ it suffices to deposit~$b$ somewhere in that interval before
leaving it. Its positive baseline then makes the total strictly
greater than~$b$. Alternatively, any infinite increment there suffices.

\heading{Sharing deposits}
All pending intervals contain the first uncommitted rank. A deposit
there reduces all outstanding obligations simultaneously. For example,
if two obligations have balances~$5/m$ and~$3/m$, a deposit of~$4/m$
leaves just~$1/m$ to pay. Thus we need only the largest balance,
provided we stay inside the common part of the intervals. We will
always leave at least two ranks available in this common part. Either
can then be the first infinite rank.

\subsection{The recursive adversary}\label{sec:adversary}

A call $\mathcal P_j(x,z)$ tries to deposit~$x$ while using little
rank length. Its level is $0\le j\le k$, its target~$x>0$ is a
multiple of~$1/m$, and~$1/z$ is a limit on the length it can use.
Let~$t$ be its total new deposits, including those of its children.
Stop the whole play as soon as the algorithm exceeds its cost budget.
Otherwise the call has two possible exits. Only thresholds are divided
by~$k$. All actual deposits remain multiples of~$1/m$.

\begin{itemize}
\item On \emph{completion}, $x\le t\le2x$ and the call has met all
obligations it created.
\item On \emph{interruption}, the last reply is a paid~$\yes$ of
budget $b\ge x/k$. Every outstanding balance from this call is at
most~$b$, including the new one.
\end{itemize}

The main guarantee is that the algorithm has paid at least~$jt/8$
during the call, \emph{excluding its interrupting examination, if any}.
The caller can therefore count that examination separately.
The purpose of increasing~$j$ is to collect another charge for the
same deposits. Section~\ref{sec:width} shows how much rank length is
needed for this recursion.

\heading{The rules}
At level zero deposit~$x$ at once and complete. At a positive level
start with~$t=0$ and~$\tau=2^{-kz}$. Between episodes complete if~$t\ge x$. Otherwise allow splits. An examination of length~$a$ and
budget~$b<a$ gives~$\yes$ for free. For~$b\ge a$ use the following rules.
\begin{enumerate}
\item If~$a<\tau$, use the increments already assigned to give the
exact reply. This creates no obligation.
\item If~$a\ge\tau$ and $b\ge x/k$, answer~$\yes$ and interrupt.
\item If~$a\ge\tau$ and $b<x/k$, answer~$\yes$ and start an episode.
Set~$b_0=b$ and the balance $u=b_0$. Since we charge for this
examination, $b_0\ge a\ge\tau$.
\end{enumerate}

\heading{An episode}
Invoke $\mathcal P_{j-1}(u,z')$ inside the common remaining interval,
choosing~$z'$ as in Section~\ref{sec:width}. Include its deposits~$v$
in~$t$. If it completes,~$v\ge u$ and the episode ends. If it
interrupts at budget~$b'\ge x/k$, propagate the interruption.
All older balances in this episode are at most~$x/k$.

Otherwise retain the interruption at this level and update
\[
                           u\gets\max\{u-v,b'\}.
\]
The first term is the old balance less the new deposits. The second
covers every obligation left by the child. If~$t\ge x$, deposit~$u$
directly and complete. If~$t<x$ and $u\le b_0/k$, deposit~$u$
directly and end the episode. Include each direct deposit in~$t$.
In the remaining case repeat the child call with the updated balance.

Each child starts while~$t<x$ and has target at most~$x/k$. It adds
at most~$2x/k$, followed by at most~$x/k$ directly. Thus throughout
the call $t\le(1+3/k)x<2x$. Every child target is at least~$\tau/k$, since smaller balances are cleared directly. Each child
interruption therefore costs at least~$\tau/k^2$.

\subsection{Why each level adds to the price}\label{sec:price}

We prove the price guarantee by induction. The assertion at level zero
is immediate. At level~$j>0$ let~$s$ be the sum of the prices~$b_0$
that started episodes and the interruption prices~$b'$ retained here.
Exclude any final interruption propagated to the caller.
Write~$t'$ for the children's deposits and~$\eta$ for the deposits
made directly at this level, so $t=t'+\eta$.

\questionheading{How much do the children deposit?}
An episode starts with balance~$b_0$. A child with entry balance~$u$
uses up $\min\{v,u\}$ of the balance. A retained interruption can
then increase it by at most~$b'$. Hence the portions used up sum to
at most~$s$. Since $v\le2u$, each child deposits at most twice the
portion it uses up. Thus~$t'\le2s$.

\questionheading{How much is deposited directly?}
Clearing small balances costs at most~$s/k$ in deposits. There can
be one more direct deposit of at most~$x/k$, when~$t$ first reaches~$x$. In that case $x\le t'+s/k\le(2+1/k)s$. Thus in all cases
\[
                   \eta\le4s/k,\qquad t'+j\eta\le6s .
\]
The induction hypothesis excludes the children's interrupting
examinations. Adding~$s$ therefore counts no examination twice.
The cost excluding the call's own last interruption is at least
\[
        s+\frac{j-1}{8}t'
         =\frac j8(t'+\eta)+\frac{8s-t'-j\eta}{8}
         \ge\frac j8t .
\]
This proves the guarantee.

\subsection{Reserving room for the recursion}\label{sec:width}

It remains to ensure that the algorithm cannot commit past the end
of a pending interval before we have paid its balance. Using the
Ackermann function of~\eqref{eq:ackermann}, put
\[
                           F_j(z)=A(2j+1,z).
\]
We use two rows per level. One determines how much length to reserve
for each successive child. The next bounds the number of ranks
needed to make even the smallest reservation possible.

Suppose~$z\ge k$, $m\ge4F_j(z)$ and a length of~$1/z$ is available
at entry, both in the uncommitted suffix and inside all inherited
pending intervals. We claim that at every stage of a call it has
consumed at most~$1/(2z)$.
On interruption, a common length of at least $1/F_j(z)$ remains in
all its pending intervals. We prove both statements by induction.
The base consumes nothing.

\heading{Number of children}
At level~$j>0$ the commitments outside child calls consume at most~$1/(4z)$ by Section~\ref{sec:entropy}. Each child starts after a
distinct paid reply, either an episode start or a retained interruption,
of price at least~$\tau/k^2$. Thus there are at most
\[
                        \nu=1+ck^2\,2^{kz}
\]
child calls. The first term also allows one initial call without a
preceding examination, as we will need at the outermost level.

\heading{Length limits for the children}
Set $a=2j-1$, so $F_{j-1}(z)=A(a,z)$ and $F_j(z)=A(a+2,z)$.
Use every other entry in the intervening row. Put
\[
           u_i=A(a+1,z+2i)\qquad(0\le i\le \nu).
\]
For child number~$i+1$, counting across all episodes, take
$z'=2u_i$. Two steps along the row give
\[
    u_{i+1}=A(a,A(a,u_i))\ge A(a,2u_i)=F_{j-1}(2u_i).
\]
Here we use $A(i,v)\ge2^v\ge2v$ for~$v\ge1$. Thus $u_{i+1}\ge2u_i$
and the children's length limits $1/(2u_i)$ sum to at most
$1/u_0\le1/(4z)$. Together with the short commitments this proves
the consumption bound.

It remains to check that $m\ge4u_\nu$, so every child can use the
induction hypothesis. Since $z\ge k=16c\ge32$,
\[
   z+2\nu\le2^{2kz}\le2^{2^z}\le A(2,z)\le u_0 .
\]
Indeed $z+2+2ck^2\le z^3\le2^z$ and $2kz\le2^z$.
Also $A(2,z-2)\ge z$, so two more steps give $A(2,z)\ge2^{2^z}$.
Similarly $A(a+2,z-2)\ge z$ gives $A(a+2,z-1)\ge A(a+1,z)=u_0$.
It follows that
\[
 u_\nu=A(a+1,z+2\nu)\le A(a+1,A(a+2,z-1))=F_j(z)\le m/4.
\]

\heading{The common remaining interval}
An episode starts with length at least $\tau\ge1/u_0$.
Consider the children in chronological order. Before child~$i+1$
the consumption bound applied to the children already started and
the short commitments leaves at least~$1/(2z)$ in the inherited
intervals. The current episode has at least~$1/u_i$ left, either
because it is new or by the preceding interruption. The child needs
only $1/(2u_i)$. When it interrupts, the old intervals have at least
$1/(2u_i)$ left, and the new ones have at least
$1/F_{j-1}(2u_i)\ge1/u_{i+1}$ left. All contain the current first
uncommitted rank. The new common length is therefore at least~$1/u_{i+1}$. A direct interruption on a long examination also
leaves at least~$\tau$ in the new interval, and inherited intervals
retain at least~$1/(2z)$ by the consumption bound. This proves the
claim even when an interruption propagates. Since $m\ge4F_j(z)$ there is
room for at least two ranks. The length limits need not be integral
multiples of~$1/m$.

\subsection{Finishing the interval lower bound}\label{sec:finish}

Assume $m\ge4F_{k+1}(k)$. Start a call of level~$k$ with target~$x=1$. After each interruption leave all unpaid obligations pending
and start another such call. For the length limits use the preceding
construction with $j=k+1$ and~$z=k$, treating these calls as its
children. This outer level makes no commitments of its own.
Each interruption costs at least~$1/k$, so at most $1+ck\le \nu$
calls start. The same common-length argument applies to all of them.

Completion would cost at least $k/8=2c$. While within budget the
interrupted calls have deposited at most $8c/k=1/2$ altogether.
The active call adds at most $1+3/k$. Counting the baseline, the
total is less than three. At any point, even inside a child call,
we can choose either of the next two ranks as the first infinite rank.
Every unpaid obligation contains both ranks. All other~$\yes$ replies
remain true by monotonicity and all~$\no$ replies are frozen.
The two choices give different answers, so the algorithm cannot halt.

A split that takes the cost above~$c$ changes no increments.
An examination that does so is also consistent. A new~$\yes$ on a
long interval can use the very next rank for infinity. A short
commitment is still covered by~\eqref{eq:entropy}, which uses only
the cost of splits. An infinite execution within budget is impossible
as well. Every charged operation costs at least~$1/m$, so eventually
only forced replies and internal computation could remain. Any
consistent input would then contradict termination.

Put $p=2k+3$, so $F_{k+1}(k)=A(p,k)$. Along each row the entries
at least double at each step. The same holds down the second column,
since $A(i+1,2)=A(i,A(i,2))\ge2A(i,2)$. Thus $A(p+1,2)\ge k+2$ and
\[
 A(p+2,2)=A(p+1,A(p+1,2))\ge A(p+1,k+2)\ge4A(p,k).
\]
As $k=16c$, it suffices that $m\ge A(32c+5,2)$. For sufficiently
large~$\alpha(m)$ take $c=\lfloor(\alpha(m)-7)/32\rfloor$. Then
$32c+6<\alpha(m)=\alpha(m,m)$, so by~\eqref{eq:inverse}
\[
        A(32c+5,2)=A(32c+6,1)\le\log m<m .
\]
This gives the lower bound of Theorem~\ref{thm:interval}.

\subsection{Allowing arbitrary comparisons}\label{sec:comparisons}

Return to unnormalized costs. In the \emph{comparison model} each
comparison of two keys costs one. The algorithm can examine any~$(\ell,r]$ with $\ell<r\le m$ provided it supplies the exact set of
labels in that interval, in any order. The price and replies are
unchanged. For example, one may examine $X_1\cup X_2$ without first
examining~$X_1$.

\begin{theorem}\label{thm:oracle}
The bounds of Theorem~\ref{thm:interval} hold in the comparison model.
\end{theorem}
\begin{proof}
For the upper bounds implement each median split by~$\Split$.
For the lower bound only the argument about the price
of exposing short intervals needs to change.

Answer each comparison so as to retain at least half of the possible
orders. We retain \emph{all} orders consistent with these answers.
Indeed the same costs by rank work in every surviving order. A legal
examination must name the correct set in every such order and yields
the same reply in all of them. Thus it eliminates no order.

Let $\lambda_1,\lambda_2,\ldots$ be the normalized lengths already
committed and~$\lambda_0$ the remaining length. After at most~$cm$ comparisons,
\[
                  m!\,2^{-cm}\le (m\lambda_0)!\prod_{i\ge1}(m\lambda_i)! ,
\]
since only the internal orders of these sets can vary.
Using $m!\ge(m/e)^m$ and $a!\le a^a$ gives
\[
              \sum_{i\ge1}\lambda_i\log(1/\lambda_i)\le c+\log e\le2c.
\]
This is the bound used in Section~\ref{sec:entropy}. The rest of
the adversary uses only the length of each examination, its budget
and the committed prefix. It applies unchanged.
\end{proof}

\subsection{Resuming examinations}\label{sec:resume}

Suppose we examine the next interval for ten units, suspend the
examination and later increase its budget to twenty. At a fixed
starting prefix we pay at most ten more units. If the prefix has
advanced, we give credit for the overlap.

More precisely, a paid examination of~$(\ell,r]$ at budget~$B$
in either model covers
\[
                  (P_\ell,\min\{P_r,P_\ell+B\}]
\]
on the prefix cost axis. Its length is the original price.
For each~$r$ charge only the length of the \emph{union} of these
intervals over all starts and budgets. Sum over different endpoints
and add the split or comparison costs. Free examinations contribute
no interval. The replies are unchanged.

For example, suppose the two budgets above are at the same endpoint,
both replies are~$\yes$ and the prefix cost advances from zero to six.
Then~$(0,10]$ and~$(6,26]$ together cost 26. To account for the credit
one number per open endpoint suffices. Store the furthest point paid
for so far. All earlier intervals start at or before the current
prefix cost, so any credit beyond that cost is continuous.

\begin{theorem}[Simulation by interval splits]\label{thm:resume}
For every deterministic comparison algorithm, even with this credit,
there is a deterministic interval algorithm using only median splits of~$X_1$ and ordinary examinations of~$X_1$, with no credit. Its worst-case
cost is at most a constant times that of the comparison algorithm.
\end{theorem}

Consequently both models retain the bounds of
Theorem~\ref{thm:interval} with resumption. Indeed allowing credit
can only reduce the upper bounds, and an interval algorithm with
credit can itself be run in the comparison model by linear selection
at each requested rank.

\heading{What the simulation preserves}
Given a real input of size~$m$, we simulate the comparison algorithm
on a \emph{virtual} input of the same size and answer rank. The order
of the virtual labels and the individual increments can differ.
We will bound the actual split and examination costs by the cost
of this one virtual execution. Counting permutations may be expensive.
Here all computation outside the charged operations is free.

\heading{Why a simulation is needed}
In the example of Section~\ref{sec:comparisons}, the real algorithm
may have to commit~$X_1$ to get to~$X_2$. The virtual algorithm may
then get a~$\yes$ on $X_1\cup X_2$ and ask about a proper prefix of~$X_1$. We know the total cost of~$X_1$ but may have no way to recover
its internal increments. The freedom to choose virtual increments
resolves this difficulty.

\subsection{Simulating one examination}\label{sec:simulation}

\heading{Two prefixes}
Answer virtual comparisons by the majority rule of
Section~\ref{sec:comparisons}. Write~$a$ for the real committed length
and $p=P_a$ for its cost. The virtual committed length~$\ell$ can
lag behind~$a$. We know the virtual costs~$\widetilde P_i$ through~$a$,
with $\widetilde P_a=p$. Beyond~$a$ the virtual input has the
unchanged real increments, which we need not know.

Whenever a real examination commits~$(a,z]$ at cost~$D$, assign
its~$z-a$ virtual increments, in order, to be
\[
                        D-(z-a)+1,\ 1,\ldots,1 .
\]
This preserves their sum and can only increase intermediate prefix
costs. Every earlier virtual examination started at or before the
old~$a$. Every earlier virtual~$\no$ also ended there or earlier.
Thus all previous replies remain valid, including each exact sum
reported on~$\no$. The answer rank is unchanged.

\heading{Answering the virtual examination}
Suppose the virtual algorithm examines~$(\ell,r]$ at budget~$B$.
Put~$v=\widetilde P_\ell$ and $u=v+B$. We must decide whether
$\widetilde P_r>u$. Repeat the following steps with~$r$ and~$u$ fixed.

\begin{enumerate}
\item If~$r\le a$, answer using the known virtual costs. Otherwise
answer~$\yes$ if $u<p+r-a$, or if a previously recorded bound
$P_r>u_0$ has~$u_0\ge u$.
\item Split the first remaining real interval at its median while
its right endpoint exceeds~$r$. This gives a first interval~$(a,z]$
with~$z\le r$.
\item Put $g=u-p\ge r-a$. Examine~$(a,z]$ at budget
$\min\{2g,3m\}$. On~$\yes$ we know
\[
                        P_r\ge P_z>p+2g .
\]
Indeed, a~$\yes$ at the cap implies infinity. Record this strict
bound for~$r$ and answer~$\yes$.
\item On~$\no$, extend the real prefix to~$z$, update the virtual
costs as above, set~$a\gets z$ and $p\gets P_z$, and repeat from step 1.
\end{enumerate}

Advance~$\ell$ to~$r$ and reveal~$\widetilde P_r-v$ only on a virtual~$\no$. Each repetition either answers or advances~$a$. Even an
infinite virtual execution would be consistent with one fixed input,
since there are only finitely many orders and extensions of the real
prefix. This proves termination.

\heading{Example}
Suppose the virtual algorithm examines~$(0,4]$ at budget 6.
The first real interval~$(0,2]$ costs 8. Our real budget is 12, so we
commit it. The virtual reply is~$\yes$, since the first two items
alone exceed 6. If we are next asked about the first item, the
virtual cost is 7. The actual increments might have been~$3,5$.
The simulation uses~$7,1$ and never needs to distinguish these cases.

\heading{Recovering the real answer}
Choose any surviving order and read off the rank of the returned
virtual label. With the final virtual increments every surviving order
gives the same transcript, so correctness forces this rank to be~$r^*$.
Commit real intervals lying strictly before it at
budget~$3m$. Split the interval containing~$r^*$ by medians, committing
earlier pieces as needed, until we have isolated the actual label.
The additional split cost is~$O(m)$ by geometric decrease.

\subsection{Paying for the simulation}\label{sec:pay}

\heading{Examinations}
All real commitments, including those during recovery, cost at most~$3m$ altogether. For each real~$\yes$ consider the interval
$J=(p,u]$ just before the reply. It has length~$g$ and the real
examination costs at most~$2g$.

The corresponding virtual examination gives~$\yes$ and is paid.
Indeed $p-v\ge a-\ell$ and $g\ge r-a$, so~$B\ge r-\ell$.
Since~$p\ge v$, the interval~$J$ lies in its virtual interval~$(v,u]$.

Consider the next real~$\yes$ while answering an examination with
the same virtual endpoint~$r$. The two real endpoints~$z$ may differ.
We must have $u'>p+2g$ or the recorded bound would have sufficed.
Also~$p'\ge p$. Hence
\[
                        (p'+u')/2> p+g=u .
\]
The right halves of the intervals~$J$ for this~$r$ are disjoint.
Each has length~$g/2$ and pays for its examination within a factor
of four. Summing over~$r$ proves the required bound with credit.

\heading{Splits}
Cut the ranks at all distinct right endpoints of virtual examinations.
Let $s_1,\ldots,s_q$ be the resulting interval sizes, now in items.
Every such prefix set is fixed across all surviving orders. It consists
of the labels already committed at the time and the set supplied for
the examination. If there are~$t$ virtual comparisons, the argument
of Section~\ref{sec:comparisons} gives
\[
      m!\,2^{-t}\le\prod_i s_i!,
      \qquad \sum_i s_i\log(m/s_i)\le t+m\log e .
\]

Every real split before recovery straddles one of these cuts.
Fix a resulting interval of size~$s$. Count its items participating
in splits at depth~$j$ of the real median partition, starting at zero.
At most two intervals split at this depth can meet it, since each
must cross one of its boundaries. Its contribution is therefore
at most $\min\{s,2\lceil m/2^j\rceil\}$.

The first $\lceil\log(m/s)\rceil$ depths contribute at most
$s\log(m/s)+s$. On all deeper levels that can still split, sum the
geometric bound~$4m/2^j$ to obtain at most~$8s$. Summing over~$s_i$
gives total split cost~$O(m+t)$.

Finally $t\ge m-1$ for $m\ge2$. Otherwise the undirected graph of
comparisons is disconnected. Concatenate the components in two orders,
placing the output label's component first in one and last in the
other. Preserve all internal orders. Both permutations satisfy the
comparisons and give the same transcript for the same increments,
but the output label changes rank. This contradicts
correctness. For~$m=1$ the label is known initially. This completes
the proof of Theorem~\ref{thm:resume}.

\subsection{Can we match the cost on every input?}\label{sec:pointwise}

Theorem~\ref{thm:resume} compares worst-case costs. Could we ask that
for every deterministic comparison algorithm~$\mathcal C$ there be a
deterministic interval algorithm~$\mathcal I$ satisfying
\[
     \operatorname{cost}_{\mathcal I}(I)=O(m+\operatorname{cost}_{\mathcal C}(I))
               \quad\text{on every labeled input } I?
\]
The answer is no. Fix a proposed order
of the labels. A comparison algorithm can check it with~$m-1$ adjacent
comparisons. If it is correct, examine singletons in that order with
budgets $1,2,4,\ldots$, capped at~$3m$, until each commits or the
answer is found. The cost is~$O(m)$ for \emph{every} choice of the
increments in that order. Indeed the geometric tests cost~$O(\delta_i)$
at each finite rank and~$O(m)$ at the first infinite one. If the order
check fails, use the general algorithm.

A deterministic interval algorithm matching this cost on each input
would cost~$O(m)$ for this one order and all increments. But the
interval lower bound fixed the order from the start. Even if we give
the interval algorithm resumption credit, the split outcomes for a
fixed order depend only on the chosen cuts. If it were fast on that
order, it could simulate the same cuts with those fixed label sets on
every order, recovering the real answer by rank at the end.
This contradicts the lower bound with credit.

For Las Vegas algorithms the expected-cost question is simpler.
On every input a correct comparison search needs at least~$m-1$
comparisons by the connectedness argument above. The randomized
interval search costs~$O(m)$ in expectation on every input.

\subsection{Which prefix costs occur in graphs?}\label{sec:profiles}

For a threshold of rank~$i$, let~$A_i$ be the set of edges among the
first~$i$ whose tails are reachable from~$s$ using just those edges.
Before the answer $a_i=P_i-i=|A_i|$. The following statement allows
the number of vertices to vary. We keep the conventions of
Section~\ref{sec:intro}, in particular distinct weights, no loops or
parallel edges, and reachability from~$s$ in the full graph.

\begin{theorem}\label{thm:profiles}
Fix $1\le r^*\le m$. An integer sequence $P_0,\ldots,P_{r^*-1}$ followed
by infinity from rank~$r^*$ onward occurs for a directed bottleneck path
instance with~$m$ edges if and only if
\[
               a_0=0,\qquad a_{i-1}\le a_i\le i\quad(1\le i<r^*).
\]
A single directed path suffices. For a spanning out-tree the only
additional condition is $m\le r^*(r^*+1)$.
\end{theorem}

Equivalently, the finite prefix costs must start at zero, increase
by at least one at every step and satisfy $P_i\le2i$. For example,~$P_1=1$ and~$P_2=5$ are impossible, since even two reachable edges give~$P_2=4$. There is no further restriction on the sizes or locations
of the jumps for the path problem.

\begin{proof}
Necessity follows since~$A_i$ can only grow and has at most~$i$
edges. For a tree, reaching all vertices with~$r^*$ edges requires
$n\le r^*+1$, so $m\le n(n-1)\le r^*(r^*+1)$.

For sufficiency build a path from~$s$, specifying the ranks of
successive edges along it. Maintain a pool of unused earlier ranks.
Process $i=1,\ldots,r^*-1$ in order. If $a_i=a_{i-1}$, put~$i$ in
the pool. Otherwise append rank~$i$ to the path and then append
$a_i-a_{i-1}-1$ ranks from the pool. There are enough since
\[
                     a_i-a_{i-1}-1\le i-1-a_{i-1}.
\]
Finally append rank~$r^*$ and all remaining pool ranks, ending at~$t$.
For the pair problem extend the path beyond~$t$ with the ranks
$r^*+1,\ldots,m$. At threshold~$i<r^*$ the first~$a_i$ edges are
present. The next edge has the rank of the next increase, or rank~$r^*$, so it blocks further travel. Thus exactly~$a_i$ edges are
reachable. Rank~$r^*$ first gives a path to~$t$.

For the tree problem stop the path at~$t$. It now has~$r^*+1$ vertices.
Place the $m-r^*$ heavier edges on arbitrary unused ordered pairs of
distinct vertices. The capacity condition is exactly what is needed.
\end{proof}

\heading{Example}
Suppose~$m=7$,~$r^*=6$ and the desired finite costs are
\[
\begin{array}{c|rrrrrr}
 i & 0&1&2&3&4&5\\ \hline
 P_i&0&1&2&5&6&10\\
 a_i&0&0&0&2&2&5
\end{array}
\]
One realization, with the edges labeled by rank, is
\[
 s\xrightarrow{3}v_1\xrightarrow{1}v_2
  \xrightarrow{5}v_3\xrightarrow{2}v_4
  \xrightarrow{4}v_5\xrightarrow{6}t\xrightarrow{7}v_7 .
\]
Rank 3 releases rank 1. Rank 5 releases ranks 2 and 4. Rank 6
reaches~$t$.

\subsection{A lower bound for the graph implementation}\label{sec:realize}

The abstract promise $P_i\le3m$ for every finite prefix
allows a jump too large to occur early in a graph. Can a search
exploit the sharper inequalities of Theorem~\ref{thm:profiles}?
We show that a fixed initial sequence of cheap edges suffices to
realize \emph{every} abstract cost sequence after it, without
rescaling the increments. We also make sure that early success
cannot make our graph tests too cheap.

\begin{corollary}\label{cor:price}
Consider a deterministic search for~$e_{r^*}$ using the lists and queue
of Section~\ref{sec:state}. The controller knows the graph size,
feasibility and the edge IDs in input order. It chooses its actions
using only comparisons of weights and the binary tests of
Lemma~\ref{lem:trial}, with the incremental cost revealed on~$\no$.
For each test it must supply exactly the IDs of the next interval~$(\ell,r]$ after the committed prefix~$E_\ell$. An unlimited test
simply asks whether the enlarged prefix is positive.
It cannot see the endpoints of edges, tentative marks, elapsed times
or the cause of a~$\yes$. It may resume an examination of the same
interval from the same committed prefix. Distinct intervals cannot
share tentative graph operations.

For either problem the worst-case time is $\Omega(m\alpha(n))$
even on acyclic graphs with $n=\Theta(m)$, all vertices reachable
from~$s$, and indegrees and outdegrees at most two. This includes
$\NestedScan$ of Sections~\ref{sec:det}--\ref{sec:account}.
\end{corollary}

\begin{proof}
Take an abstract comparison instance with~$q$ items, prefix costs~$P_i$ and answer rank~$r^*$. Use~$4q$ cheap edges in a known order,
followed by~$q$ key edges in the unknown order of the labels. Fix
their input IDs independently of the hidden order and increments.
Writing~$P^G$ for the graph costs, we want
\[
      P^G_j=j\quad(0\le j\le4q),\qquad
      P^G_{4q+i}=4q+P_i\quad(0\le i\le q).
\]

\heading{A fixed graph}
Use the path $v_0=s\to v_1\to\cdots\to v_{4q+1}=t$ and add the~$q-1$ edges $v_j\to v_{j+2}$ for $3q+1\le j\le4q-1$.
Thus $n=4q+2$ and $m=5q$. The topology is fixed. Which edge ID occupies
which position can depend on the hidden input.

Use the pool construction of Theorem~\ref{thm:profiles} up to but
excluding the answer edge. The~$4q$ cheap edges all enter the pool
initially. At key rank~$i<r^*$ the required reachable length is
$P_i-i\le3q$, which is nondecreasing and within the available
number of edges. Append the answer key, then fill the path with
unused edges preceding that key. There are enough since at least~$4q+1$ edges are at or below the answer. Place all remaining
edges on the shortcuts. The graph answer has rank $4q+r^*$.

Before the answer every shortcut tail is beyond the reachable path
and no shortcut can be used. At the answer the entire path is present.
This proves the two identities for both problems. In particular,
after \emph{any} negative prefix the last reached vertex has index
at most~$3q$. Reaching~$t$ now requires at least $(q+1)/2$ new
inspections, since each edge advances at most two positions.

\heading{Simulating an examination}
Keep the same key edges committed in the graph and the abstract
search. Suppose a graph test at budget~$B$ includes~$a$ new cheap
edges and~$g$ new keys. If~$g=0$, answer directly, committing exactly
when~$B\ge a$. Otherwise its cost is~$a+D$, where~$D$ is the increase for those~$g$ keys. If $B<a+g$, answer~$\yes$ directly. In all other cases
examine just the named keys at budget
\[
                         \min\{3q,B-a\}.
\]
Use~$3q$ for an unlimited budget. The reply is correct and a~$\no$
reveals the exact sum to commit.

Even with credit across different starting prefixes, the numerical
test prices suffice. Translating each paid abstract interval on the
cost axis by~$4q$ puts it inside the corresponding graph cost interval.
Right endpoints correspond by the same shift of ranks. This proves
the lower bound for tests priced by prefix cost alone.

A negative reply pays for~$D$ in actual graph work. A timeout pays~$B$.
On early success at least~$(q+1)/2$ new inspections pay for an
abstract price of at most~$3q$ within a constant factor.
Group graph tests by the pair of rank endpoints~$(\ell,r]$.
Within a group the abstract cost intervals start at the same point
and are nested. Their union costs at most six times the actual work
of the group, even with resumption. Summing these lengths over groups
bounds the union price, and distinct groups share no tentative operations.

For $m=5q+j$, $0\le j<5$, use~$4q+j$ cheap edges, extend the
path by~$j$ positions and keep the shortcuts on its last~$q+1$
vertices. All estimates continue to hold.

Each comparison of two keys costs a graph comparison, and the answer
key identifies the required label. Theorem~\ref{thm:resume} now applies.
Indeed, for $i=\alpha(q)$ we have $A(i+1,1)=A(i,2)\ge2^{A(i,1)}>q$.
Thus $\alpha(n)\le\alpha(q)+1$ for all large~$q$ since $n\le4q+6$.
\end{proof}

The restriction on information is essential. A topological pass on
these graphs computes all bottleneck values in linear time. The
bound leaves open the use of path certificates and unfinished scans
shared across different thresholds.
\end{document}